\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,needspace}

\usepackage[textwidth=6.5in,vmargin=1in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem,fancyhdr,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{25,61,79}
\definecolor{sea}{RGB}{0,118,110}
\definecolor{pale}{RGB}{222,236,238}
\hypersetup{pdfsubject={Odd faces, balanced colorings and homomorphisms to cycles},
 pdfkeywords={circular coloring, fractional coloring, signed graph, winding number},
 pdftitle={Circular and fractional colorings of plane and signed graphs},
 pdfauthor={Amir Jafari}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\RZ}{\R/\Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bd}{\partial}
\newcommand{\one}{\mathbf 1}
\newcommand{\sm}{\setminus}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}

\newcommand{\fb}{\chi_{\mathrm{fb}}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\wmax}{W_{\max}}
\newcommand{\gK}{\mathsf K}
\newcommand{\gKs}{\mathsf K^{\circ}}
\newcommand{\gD}{\mathsf D}
\newcommand{\gW}{\mathsf W}
\newcommand{\gT}{\mathsf T}
\newcommand{\gQ}{\mathsf Q}
\newcommand{\gP}{\mathsf P}

\newcommand{\topic}[1]{\par\Needspace{3\baselineskip}\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\room}[1]{\par\begingroup\dimen0=\pagetotal\advance\dimen0 by #1\relax
 \ifdim\dimen0>\pagegoal\vfil\penalty-10000 \fi\endgroup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.2em}
\setlist[enumerate,1]{label=\textup{(\alph*)}}

\tikzset{
 vx/.style={circle,inner sep=1.5pt,fill=ink},
 sv/.style={circle,inner sep=1.15pt,fill=ink},
 lab/.style={font=\small},
 slab/.style={font=\footnotesize},
 neg/.style={ink,line width=.65pt},
 plus/.style={sea,line width=2.1pt},
 >={Stealth[length=5pt,width=4pt]}}

\title{\vspace*{-.6in}\color{ink}\bfseries Circular and fractional colorings\\[2pt]of plane and signed graphs}
\author{Amir Jafari\\[2pt]\small New Uzbekistan University, Tashkent, Uzbekistan\\[-1pt]
\small\texttt{a.jafari@newuu.uz}}
\date{\small December 2026}
\begin{document}
\maketitle
\vspace{-1.4em}

\begin{abstract}
We prove that a connected plane graph of odd girth $\ell\ge3$ with
$t>0$ odd faces has circular chromatic number at most
$2\ell/(\ell-2+2/t)$. For every positive even $t$ the bound is
attained for infinitely many $\ell$. We extend it to signed graphs
and to nonnegative edge demands. A weighted fractional coloring bound
is exact for every vertex demand when $t=2$. For larger $t$, merging
selected odd faces can give a sharper bound.

For simple signed subcubic graphs we classify balanced $(a,b)$-colorings
for $a/b\ge3/2$. This settles the componentwise form of the
$(8,5)$-coloring conjecture of Hu et~al. The proof uses Li and Wang's
six-label theorem. We also characterize when subdivision permits a
coloring with prescribed winding numbers.

A connected plane graph of odd girth at least nine maps to $C_5$ if
it has at most sixteen odd faces. For simple subcubic plane graphs of odd girth at least nine,
we can drop the face bound if in each block at most sixteen edges join
vertices of degree three in that block. The proof for fifteen and sixteen such edges is computer-assisted.
\end{abstract}

\noindent{\small\textbf{2020 Mathematics Subject Classification.}
Primary 05C15. Secondary 05C22, 05C10, 05C21.}

\section{Introduction}\label{sec:intro}

The circular chromatic number $\chi_c(G)$ is the least circumference
of a circle on which one can place the vertices of $G$ so that adjacent
vertices are at distance at least one. A shortest odd cycle of length
$\ell$ forces $\chi_c(G)\ge 2\ell/(\ell-1)$. Our first result gives
an upper bound for every possible number of odd faces.

\begin{thm}[Odd faces]\label{intro:color}
Let $G$ be a connected loopless plane graph of finite odd girth $\ell$
with $t$ odd faces, counting the outer face if it is odd. Then
\[
                \chi_c(G)\le\frac{2\ell}{\ell-2+2/t}.
\]
Equality holds whenever $t=2$. For each positive even $t$ there
are examples attaining equality for infinitely many $\ell$.
\end{thm}

When $t=2$ a shortest odd cycle determines $\chi_c(G)$. For larger
$t$ subdivided wheels attain the bound
(Proposition~\ref{wheel}). The proof works with arbitrary edge demands
and replaces odd faces by negative faces in a signed graph
(Theorem~\ref{edge} and Corollary~\ref{chi}).

\topic{From circular to fractional colorings}
For nonnegative vertex demands $w_v$, let $\chi_f(G,w)$ be the
minimum total weight of independent sets covering each vertex $v$
to weight at least $w_v$. Write $w(C)=\sum_{v\in V(C)}w_v$.

\begin{thm}[Vertex demands]\label{intro:weighted}
For a connected loopless plane graph with $t>0$ odd faces,
\[
 \chi_f(G,w)\le\max\left\{\max_{uv\in E(G)}(w_u+w_v),\
 \max_{C\ {\rm odd}}\frac{2w(C)}{|C|-2+2/t}\right\}.
\]
If $t=2$, equality holds for every $w$.
\end{thm}

The proof assigns arcs of lengths $w_v$ to the vertices. Sampling a
point gives an independent set. A second construction, using antipodal
arcs, gives a fractional cover by balanced sets in a signed graph
(Theorem~\ref{cover}). The number of odd faces can sometimes be
reduced before applying the bound. In Section~\ref{sec:cancel} we
merge selected faces and charge for the vertices needed to cover the
deleted edges. In Example~\ref{strict}, retaining two of four odd faces
gives the exact value $5/2$. Retaining all four gives $20/7$ and
retaining none gives $18/7$.

\topic{Balanced colorings beyond the plane}
In a signed graph a vertex set is
\emph{balanced} if it induces no cycle with an odd number of negative
edges. Let $\fb(G,\sigma)$ be the minimum weight of a fractional
cover by balanced sets with unit demands. A balanced $(a,b)$-coloring
is a list of $a$ balanced sets covering each vertex exactly $b$ times.
The next theorem gives an integral coloring at every admissible ratio
at least $3/2$.

\begin{thm}[Balanced colorings]\label{intro:balanced}
Let $(G,\sigma)$ be a simple signed subcubic graph. For positive
integers $a,b$ with $a/b\ge3/2$, a balanced $(a,b)$-coloring exists
if and only if $\fb(G,\sigma)\le a/b$. In particular, a balanced
$(8,5)$-coloring exists if and only if no block is, up to switching,
the all-negative $K_4$ or the graph obtained from it by replacing
one edge by a two-edge path of opposite signs.
\end{thm}

Using Li and Wang's theorem \cite{LW}, we identify five exceptional
blocks accounting for all values of $\fb$ above $3/2$, namely
$8/5$, $5/3$ and $2$ (Theorem~\ref{palette}). The $(8,5)$ criterion
settles the componentwise form of a conjecture of Hu et~al.\
\cite[Conjecture~18]{Hu}. Corollary~\ref{hu} answers their two
questions on critical graphs and gives a balanced $(3,2)$-coloring
at negative girth at least five.

\topic{Winding numbers}
The same six labels used for balanced colorings record how far a
coloring travels around each cycle. This gives a second way to control
circular colorings, without a face count. Replace each edge $e$ of
a simple signed graph $K$ by a path $P_e$ with the same sign product.
Write $L(C)=\sum_{e\in C}|P_e|$. A six-label coloring assigns labels
modulo six, with increments $3\nu_e+y_e$ where $\nu_e$ indicates a
negative edge and $y_e\in\{0,\pm1\}$. In a traversal of $C$ put
$W(C)=\sum_{e\in C}y_e/3$, taking errors in the traversal direction.

\begin{thm}[Subdivision with prescribed winding]\label{intro:wind}
Fix a six-label coloring of $K$ and an integer $p\ge2$.
The subdivision admits a circular $2p/(p-1)$-coloring preserving
its winding numbers if and only if
\[
                L(C)\ge p\,|W(C)|\qquad\text{for every cycle $C$ of $K$}.
\]
\end{thm}

Here the total signed error on the expanded cycle, in turns, must be
$W(C)/2$. Theorem~\ref{winding} allows arbitrary edge tolerances. In the plane the
same condition has a description in terms of facial sums
(Theorem~\ref{common}). We give the link with modular flows on the
dual in Section~\ref{sec:count}.

\topic{Maps to odd cycles}
A homomorphism to $C_p$ labels the vertices modulo $p$ with steps
$\pm1$ on edges. For odd $p\ge3$ the planar Jaeger--Zhang conjecture
\cite{Ja,Zh} asks whether odd girth at least $2p-1$ suffices.
Gr\"otzsch \cite{Gr} settled $p=3$. Dvo\v r\'ak and Postle
\cite[Corollary~4]{DP} proved that eleven suffices for $p=5$, and
Naserasr \cite[Corollary~5]{N} proved the bound $2p+1$ in general.

\begin{cor}[Facial sums]\label{intro:faces}
For odd $p\ge3$, a connected plane graph of odd girth at least
$2p-1$ with at most $2p+6$ odd faces maps to $C_p$. The steps
can be chosen to sum to zero around each even face and to
$\pm p$ around each odd face. For $p=3$ we may allow fourteen odd faces.
\end{cor}

For $p=5$ this gives sixteen odd faces. A different condition works
even if the number of odd faces is arbitrarily large.

\begin{thm}[Maps to the five-cycle]\label{intro:five}
A simple subcubic plane graph of odd girth at least nine maps to $C_5$
if each block $B$ has at most sixteen edges $uv$ with $d_B(u)=d_B(v)=3$.
\end{thm}

To prove Theorem~\ref{intro:five}, consider a minimal subgraph with
no map to $C_5$. It has at least eighteen odd faces by
Corollary~\ref{intro:faces}. The density bound of Dvo\v r\'ak and
Postle then forces at least fifteen edges joining degree-three vertices.
Theorems~\ref{fourteen} and~\ref{direct} give the details, with the
finite verification for fifteen and sixteen in Appendix~\ref{app:finite}.

\topic{Why even cycles matter}
For odd $p$ the facial criterion of Section~\ref{sec:facial} and
Proposition~\ref{hom} asks for integers $D(f)$ with
\begin{equation}\label{intro:D}
 D(f)\equiv |f|\pmod2,\qquad \sum_fD(f)=0,\qquad
 p\left|\sum_{f\text{ inside }C}D(f)\right|\le |C|
 \quad\text{for every cycle }C .
\end{equation}
Here $pD(f)$ is the sum of the steps with the face $f$ on the left.
Even cycles can force two signs to be opposite
(Figure~\ref{fig:intro}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
% octagon with a path of length five between opposite corners
\begin{scope}[shift={(-3.7,0)}]
\foreach \i in {0,...,7}{\coordinate (o\i) at ({180-45*\i}:1.75);}
\foreach \i [evaluate=\i as \x using {-1.75+0.7*\i}] in {1,...,4}{\coordinate (m\i) at (\x,0);}
\fill[pale] (o0)--(o1)--(o2)--(o3)--(o4)--(m4)--(m3)--(m2)--(m1)--cycle;
\draw[line width=1.5pt,sea] (o0)--(o1)--(o2)--(o3)--(o4)--(o5)--(o6)--(o7)--cycle;
\draw[neg] (o0)--(m1)--(m2)--(m3)--(m4)--(o4);
\foreach \i in {0,...,7}{\node[vx] at (o\i) {};}
\foreach \i in {1,...,4}{\node[vx] at (m\i) {};}
\node[lab] at (0,.78) {$D(F_1)=+1$};
\node[lab] at (0,-.78) {$D(F_2)=-1$};
\node[lab,sea] at (1.75,1.25) {$C$};
\end{scope}
\begin{scope}[shift={(3.3,0)}]
\coordinate (f) at (0,.8); \coordinate (g) at (0,-.8);
\foreach \b in {-44,-22,0,22,44}{\draw[neg] (f) to[bend left=\b] (g);}
\foreach \x in {-1.05,-.35,.35,1.05}{
 \draw[neg] (f)--(\x,1.85); \draw[neg] (g)--(\x,-1.85);}
\draw[sea,densely dashed,line width=1pt] (0,0) ellipse (1.35 and 1.38);
\node[vx,label={[lab]right:$f_1$}] at (f) {};
\node[vx,label={[lab]right:$f_2$}] at (g) {};
\node[lab,sea,anchor=west] at (1.4,.35) {$S=\{f_1,f_2\}$};
\node[lab,sea,anchor=west] at (1.4,-.2) {$|\delta(S)|=8$};
\end{scope}
\end{tikzpicture}
\caption{Two faces of length nine share a path of length five.
The enclosing $8$-cycle forces opposite signs at $p=5$. In the dual
detail on the right, the eight links leaving the dashed region
continue to the outer face.}
\label{fig:intro}
\end{figure}

The routing theorem of the companion paper \cite{Flow}, stated here
as Theorem~\ref{routing}, lets us put opposite signs on two equal
classes of odd faces and zero on the even faces. For odd girth at
least nine and $0<t\le16$, the absolute sum $j$ inside a cycle $C$
satisfies $j\le t/2\le8$ and $|C|\ge9tj/(2t-2)\ge24j/5$.
Hence $5j-|C|\le j/5\le8/5$. This difference is even by facial parity,
so $5j\le|C|$. The general argument appears in
Corollary~\ref{few}.

\section{Colorings and cuts}\label{sec:prelim}

Graphs are finite. We allow loops and parallel edges unless the
graph is called simple. A link has distinct ends. A loop contributes two to the
degree and each occurrence of an edge contributes one to the length of
a face. Cycles are connected $2$-regular subgraphs, including loops and
digons. The odd girth of a graph with no odd cycle is infinite.

\subsection{Signed graphs and circular colorings}\label{sec:signed}

A signed graph $(G,\sigma)$ has signs $\sigma(e)\in\{\pm1\}$.
Write $\nu_e=1$ for a negative edge and $0$ otherwise. A walk has
the product of the signs of its edge occurrences. The negative
girth is the length of a shortest negative cycle, or infinity in
a \emph{balanced} graph, one with no such cycle. Switching at a set
reverses the signs on its cut and preserves all closed-walk signs.
In a balanced connected graph switching a spanning tree positive
makes all edges positive, by the fundamental cycles.

Write $\norm{x}$ for distance to zero in $\RZ$. A circular
$r$-coloring, $r\ge2$, assigns phases $\theta(v)\in\RZ$ satisfying
\begin{equation}\label{coloring}
 \norm{\theta(v)-\theta(u)-\nu_e/2}\le 1/2-1/r
 \qquad(e=uv).
\end{equation}
On a circle of circumference $r$, a negative edge requires distance
at least one between its colors. A positive edge requires distance
at least one from the antipode of the other color. Thus the all-negative
signature gives ordinary circular coloring \cite{Zhu}. We use the
convention of \cite{N}, reversing the signs used for circular coloring
in \cite{NWZ,LW}.

Write $\chi_c(G,\sigma)$ for the least feasible $r$, and $\chi_c(G)$
in the ordinary case. A negative loop gives value infinity. Otherwise
choose pairwise distinct, nonantipodal phases to see that some finite
$r$ works. Compactness gives the minimum. Switching adds a half-turn
to the affected phases and does not change feasibility. The \emph{error}
$h_e$ is the unique representative in $(-1/2,1/2)$ of
$\theta(v)-\theta(u)-\nu_e/2$ on an edge directed from $u$ to $v$.
Reversing $e$ negates $h_e$.

\subsection{Dual boundaries and cuts}\label{sec:cuts}

We will use the following notation on a dual graph $H=(V,E)$.
Choose reference directions. For a vector $g$ on the edges let
$\bd g(v)$ be its net outflow at $v$. A loop contributes zero.
Write $b(S)$ and $c(F)$ for sums of vertex and edge values over sets,
$\one_T$ for the indicator of $T$, and $\one$ for the all-ones vector.
Write $\delta(S)$ for the cut with shore $S$ and $d(S)=|\delta(S)|$.
Cancellation at the internal edges gives
\begin{equation}\label{cutbound}
           |\bd g(S)|\le\sum_{e\in\delta(S)}|g_e|.
\end{equation}

\begin{lem}[Cut criterion]\label{feasible}
Let $c_e\ge0$. There is a real vector $g$ with $\bd g=b$ and
$|g_e|\le c_e$ if and only if $|b(S)|\le c(\delta(S))$ for all $S$.
For integral data $g$ can be chosen integral.
\end{lem}
\begin{proof}
Necessity is \eqref{cutbound}. For sufficiency the cut of $V$ first
gives $b(V)=0$. Replace each edge by opposite arcs of capacity $c_e$.
Supply $b(v)$ at each positive vertex from a source and drain
$-b(v)$ at each negative vertex to a sink. A cut with original
vertices $S$ on the source side exceeds the total supply by
$c(\delta(S))-b(S)\ge0$. Apply max-flow min-cut and subtract the
opposite arc flows, using integrality when available.
\end{proof}

Write $O(F)$ for the odd-degree vertices of an edge set $F$ and
$O(H)=O(E)$. An even vertex set $T$ determines the \emph{$T$-cuts},
those with $|S\cap T|$ odd, and the \emph{$T$-joins}, sets $J$ with
$O(J)=T$. In a connected graph a join exists by pairing the terminals
and taking the symmetric difference of paths between paired vertices.
Counting ends gives
\begin{equation}\label{handshake}
       |\delta(S)\cap F|\equiv |S\cap O(F)|\pmod2 .
\end{equation}
A balanced signing of $T$ takes values $\pm1$ on $T$ and zero off $T$,
with total zero.

For an integer $p\ge1$, let $\D_p(H,T)$ consist of $D\in\Z^V$ with
\begin{equation}\label{Dp}
 D\equiv\one_T\pmod2,\qquad p|D(S)|\le d(S)\quad(S\subseteq V).
\end{equation}
Thus $D(V)=0$. By Lemma~\ref{feasible}, for integral $D$ the cut
inequalities are equivalent to
\begin{equation}\label{Dg}
             pD=\bd g\qquad\text{for some }g\in\{0,\pm1\}^E .
\end{equation}

\begin{lem}[Orienting the dual]\label{modorient}
Suppose $T=O(H)$, $p\ge3$ is odd and $D\in\D_p(H,T)$. There is
an orientation of $H$ with net outflow $pD$ when each edge has
value one. There is also an orientation with net outflow $D$ at
unit values which supports a circular $2p/(p-1)$-flow.
\end{lem}
\begin{proof}
Orient the nonzero edges of $g$ by their signs. The remaining degrees
are even by \eqref{handshake}, so complete the orientation by Euler
tours. In this orientation the constant edge vector $(p-1)/(2p)$
has integral boundary $(p-1)D/2$. It can be rounded to a binary
vector $z$ of the same boundary. Indeed, the fractional edges have
no vertex of degree one. Push flow around a cycle of them until an
edge becomes integral and repeat. Reverse the edges with $z_e=1$.
The unit imbalance is now $D$, and the circulation
$\one-2pz/(p-1)$ in the first orientation has precisely these new
directions and magnitudes in $\{1,(p+1)/(p-1)\}$.
\end{proof}

\begin{lem}[Oriented joins]\label{joins}
If a signing $D$ of $T$ lies in $\D_p(H,T)$, $H$ contains $p$
edge-disjoint $T$-joins that can each be oriented with boundary $D$.
\end{lem}
\begin{proof}
On the support of $g$ in \eqref{Dg}, orient by sign and round the
constant $1/p$ as in Lemma~\ref{modorient}. The selected edges have
boundary $D$, so they form a $T$-join. The remaining edges have
boundary $(p-1)D$. Repeat until all $p$ joins have been obtained.
\end{proof}

\subsection{Routing face residues}\label{sec:route}

Here is the cut estimate from the companion paper that we use for
the general plane coloring bounds. A set $S$ is \emph{active} for
$\beta\colon V\to\RZ$ if $\beta(S)\ne0$ in $\RZ$.

\begin{thm}[Routing {\cite[Theorem~3.2]{Flow}}]\label{routing}
Let $\beta(V)=0$ and suppose that $\beta$ has $t\ge2$ nonzero
entries. Let $c_e\ge0$ and let $\kappa$ be the smallest capacity
$c(\delta(S))$ of an active cut. If $\kappa>0$, there is a real
vector $h$ on the edges with
\[
  \bd h\equiv\beta\pmod1,\qquad
  |h_e|\le\frac{t-1}{t\kappa}c_e,\qquad
  |\bd h(v)|\le\frac{t-1}{t}\quad(v\in V).
\]
\end{thm}

The two estimates serve different purposes. For arbitrary edge
demands, we need the capacity bound on each edge. For maps to cycles,
we also need the outflow bound at each vertex. It forces zero
outflow at a vertex of residue zero and leaves only the choice of
sign at a vertex of residue $1/2$.

\begin{cor}\label{disc}
Let $T$ be an even set of $t>0$ vertices. If every $T$-cut has at
least $\ell>0$ edges, there is a balanced signing $\varepsilon$ of
$T$ satisfying
\[
       |\varepsilon(S)|\le\frac{2(t-1)}{t\ell}d(S)\qquad(S\subseteq V).
\]
\end{cor}
\begin{proof}
Use unit capacities and $\beta=\one_T/2$. The active cuts are the
$T$-cuts, and $\varepsilon=2\bd h$ is a balanced signing. Apply
\eqref{cutbound}.
\end{proof}

\section{Facial vectors and weighted colorings}\label{sec:plane}

\subsection{Cycles and cuts}

Let $G$ be a connected plane graph with dual $H$. Identify corresponding
edges and direct each dual edge from the face on the left of its primal
edge to the face on the right. For values $\omega_e$ in an abelian group,
write $\omega(W)$ for the sum along a walk $W$, negating the terms
traversed backwards. The facial walk $\bd f$ keeps $f$ on its left.
Thus
\begin{equation}\label{facesum}
 \omega(\bd f)=\bd\omega(f).
\end{equation}
Indeed, a forward step corresponds to a dual edge leaving $f$, a
backward step to one entering it. The two steps on a bridge cancel.

\begin{lem}\label{cyclecut}
Let $\omega$ be a function on the edges of $G$ with values in any abelian group.
\begin{enumerate}
\item Let $C$ be a cycle of $G$ with a chosen traversal, and let $S$ be the set of faces on
its left. Then $\delta_H(S)$ is the edge set of $C$, and $\omega(C)=\bd\omega(S)$.
\item For every $S\subseteq V(H)$ the cut $\delta_H(S)$ is the disjoint union
of the edge sets of consistently traversed cycles $C_1,\dots,C_k$ of $G$ such that
$\bd\omega(S)=\omega(C_1)+\dots+\omega(C_k)$ for every $\omega$.
\end{enumerate}
\end{lem}

\begin{proof}
Sum \eqref{facesum} over $f\in S$. Opposite traversals cancel, leaving
exactly the edges of $\delta_H(S)$, each with $S$ on its left.
In (a) the Jordan curve theorem identifies these traversals with $C$.
In (b) the remaining traversals still enter each vertex as often as they
leave it, so they split into directed cycles.
\end{proof}

For capacities $c_e\ge0$ it follows that
\begin{equation}\label{girthcut}
 \min_{\omega(C)\ne0} c(C)=\min_{\bd\omega(S)\ne0} c(\delta_H(S)).
\end{equation}
Indeed, every cycle on the left gives a cut on the right and every
cut on the right contains a cycle on the left. Empty minima are infinite.

Call a face \emph{negative} when its facial walk is negative.
For $\omega=\nu/2$ in $\RZ$, a cycle or facial walk has sum $1/2$
if negative and zero otherwise. Thus $\bd\omega$ is $1/2$ on
the negative faces and zero elsewhere. Their number is even, since
$\bd\omega$ has total zero. In the all-negative signature these are
the odd faces.

\subsection{Facial vectors}\label{sec:facial}

Let $(G,\sigma)$ be a connected signed plane graph with dual $H$, and let $T$ be the
set of its negative faces. Let $\theta$ be a circular coloring with errors $h_e$ as in
Section~\ref{sec:signed}. The function
\[
 D=2\,\bd h\colon V(H)\to\R
\]
is called the \emph{facial vector} of $\theta$.

\begin{lem}\label{facial}
Let $p\ge2$ be an integer. The facial vectors of the circular
$2p/(p-1)$-colorings of $(G,\sigma)$ are exactly the elements of $\D_p(H,T)$. In
particular, $\chi_c(G,\sigma)\le2p/(p-1)$ if
and only if $\D_p(H,T)$ is not empty.
\end{lem}
\begin{proof}
For $r=2p/(p-1)$ the number $\frac12-\frac1r$ is equal to $1/(2p)$. So in such a
coloring all errors satisfy
$|h_e|\le1/(2p)$. The differences $\theta(v)-\theta(u)\equiv\frac12\nu_e+h_e$ add up to
zero around a face
$f$. Hence $\bd h(f)\equiv\frac12\bd\nu(f)$ modulo one, and $D(f)=2\bd h(f)$ is an integer,
which is odd if and only if $f\in T$. Moreover, by \eqref{cutbound},
\[
 p\,|D(S)|=2p\,|\bd h(S)|\le2p\sum_{e\in\delta(S)}|h_e|\le d(S).
\]
So $D\in\D_p(H,T)$.

Conversely, let $D\in\D_p(H,T)$. By \eqref{Dg} we have $pD=\bd g$ with
$g_e\in\{0,\pm1\}$. Put $h=g/(2p)$. Then $\bd h=\frac12D$, and the function
$\omega=\frac12\nu+h$ satisfies
\[
 \bd\omega(f)\equiv\tfrac12\bigl(\bd\nu(f)+D(f)\bigr)\equiv0\pmod1
\]
for every face $f$, since $\bd\nu(f)$ and $D(f)$ have the same parity. By
Lemma~\ref{cyclecut}(a) the sum of $\omega$ around every
cycle vanishes modulo one. So we can choose a vertex $v_0$ and define $\theta(v)$ as the sum of
$\omega$ along any path from $v_0$ to $v$. The errors of $\theta$ are
the numbers $h_e$, and its facial vector is $D$.
\end{proof}

\topic{Why cycle inequalities suffice}
Let $D$ be an integral vector on the faces with $D(V(H))=0$. Since the dual is connected, a real vector $\omega$
with $\bd\omega=D$ exists, for instance by sending the demands along
a spanning tree. Suppose $p|D(S)|\le d(S)$ for the interiors of all
cycles. The same holds on their exteriors by the zero total. For an
arbitrary shore $S$ use the cycles in Lemma~\ref{cyclecut}(b).
Part (a) gives $p|\omega(C_i)|\le |C_i|$, regardless of which side
of $C_i$ is on the left. Summing proves the cut inequality for $S$.
In particular this works at a face whose boundary walk repeats
vertices. In the all-negative case \eqref{Dp} is therefore exactly
\eqref{intro:D}.

\subsection{Approximating prescribed differences}

\begin{thm}\label{offsets}
Let $G$ be a connected plane graph, $c_e\ge0$ and $\omega_e\in\RZ$.
Put $\beta(f)=\omega(\bd f)$, $t=|\{f:\beta(f)\ne0\}|$ and
$L=\min_{\omega(C)\ne0}c(C)$. Consider the least $\eta\ge0$ for which
some phases $\theta\colon V(G)\to\RZ$ satisfy
\[
 \norm{\theta(v)-\theta(u)-\omega_e}\le\eta c_e
 \qquad(e=uv\text{ directed from }u\text{ to }v).
\]
If $t=0$ the optimum is zero. If $t>0$ and $L=0$ no finite multiplier
works. Otherwise, for $t>0$ and $L>0$,
\[
 \eta\le\frac{t-1}{tL}.
\]
For two exceptional faces with residues $a,-a$ and $L>0$, the optimum
is $\norm{a}/L$.
\end{thm}
\begin{proof}
Any real routing $h$ of $\beta$ modulo one makes $\omega-h$ sum to
zero around every cycle, by Lemma~\ref{cyclecut}(a). Integrating
along paths gives phases with errors at most $|h_e|$. For $t=0$ use
$h=0$. For $t>0$ and $L>0$, apply Theorem~\ref{routing}, since
\eqref{girthcut} identifies $L$ with the least active cut capacity.

Conversely, summing errors around a cycle gives
$\norm{\omega(C)}\le\eta c(C)$, ruling out $L=0$. With two exceptional
faces every active cut separates them. A minimizing cycle therefore
has sum $\pm a$, giving $\eta\ge\norm{a}/L$. Choose a real representative
of $a$ of magnitude $\norm{a}$ and its opposite at the other face.
Lemma~\ref{feasible} routes this pair with capacities $\norm{a}c_e/L$.
\end{proof}

\subsection{Circular colorings with edge demands}

On a signed graph without negative loops, replace the unit separation
in \eqref{coloring} by an \emph{edge demand} $a_e\ge0$ on a circle of
circumference $r>0$. In units of the circumference the requirement is
\begin{equation}\label{demand}
 \norm{\theta(v)-\theta(u)-\tfrac12\nu_e}\le\frac12-\frac{a_e}r
 \qquad\text{for every edge $e$ from $u$ to $v$.}
\end{equation}

\room{10\baselineskip}
\begin{thm}[Weighted circular coloring]\label{edge}
Let $(G,\sigma)$ be a connected signed plane graph without negative loops, and
let $t$ be the number of its negative faces. A coloring with \eqref{demand} exists if
\begin{equation}\label{edgecond}
 r\ge2a_e\text{ for every edge $e$},\qquad
 r\Bigl(|C|-2+\frac2t\Bigr)\ge2a(C)\text{ for every negative cycle $C$,}
\end{equation}
where the second condition is omitted if $t=0$. If $t=0$ or $t=2$, the
conditions \eqref{edgecond} are also necessary.
\end{thm}

\begin{proof}
Take $\omega=\nu/2$ and $c_e=1/2-a_e/r$. Nonnegativity of $c_e$ is
necessary. For $t>0$ the cycle condition is $c(C)\ge(t-1)/t$ on
negative cycles. Theorem~\ref{offsets} now gives a multiplier at most
one, also when $t=0$. For $t=2$ the cycle condition is necessary
because the errors on each negative cycle sum to $1/2$ modulo one.
\end{proof}

\begin{cor}\label{chi}
Let $(G,\sigma)$ be a connected signed plane graph of finite negative girth $\ell\ge2$
with $t$ negative faces. Then
\[
 \chi_c(G,\sigma)\le\frac{2\ell}{\ell-2+2/t},
\]
with equality if $t=2$.
\end{cor}
\begin{proof}
Let $a_e=1$. The second condition in \eqref{edgecond} becomes
$r\ge2|C|/(|C|-2+2/t)$. The right side decreases when $|C|$ increases, and it is at
least two. So the conditions reduce to the case $|C|=\ell$.
\end{proof}

\subsection{Fractional covers with vertex demands}\label{sec:covers}

For demands $w_v\ge0$, a fractional cover assigns nonnegative weights
to admissible vertex sets so that the sets containing each $v$ have
total weight at least $w_v$. Write $\chi_f(G,w)$ for the minimum total
weight using independent sets and $\fb(G,\sigma;w)$ for the minimum
using \emph{balanced sets}, those inducing no negative cycle. For
$w=\one$ the latter is the fractional balanced chromatic number
\cite{Hu,NPPZ}.

Put $w_*=\max_vw_v$ and $w(C)=\sum_{v\in V(C)}w_v$. For an even integer $s\ge2$ let
\begin{align}
 F_s(G,w)&=\max\Bigl\{w_*,\ \max_{uv\in E(G)}(w_u+w_v),\
  \max_{C\text{ odd}}\frac{2w(C)}{|C|-2+2/s}\Bigr\},\label{Ford}\\
 F_s(G,\sigma;w)&=\max\Bigl\{w_*,\
  \max_{C\text{ negative}}\frac{w(C)}{|C|-2+2/s}\Bigr\}.\label{Fsig}
\end{align}
For $s=0$ the terms with cycles are omitted. Terms over an empty set are also omitted.
The numbers $F_s$ do not
decrease when $s$ increases.

\begin{thm}[Fractional covers]\label{cover}
Let $G$ be a connected plane graph.
\begin{enumerate}
\item If $G$ has no loops and $t$ odd faces, then $\chi_f(G,w)\le F_t(G,w)$.
\item If $\sigma$ is a signature of $G$ without negative loops and with $t$ negative faces, then
$\fb(G,\sigma;w)\le F_t(G,\sigma;w)$.
\end{enumerate}
For $t=0$ and for $t=2$ both inequalities are equalities for every $w$.
\end{thm}

\begin{proof}
Assume $w\ne0$. Use edge demands $a_{uv}=(w_u+w_v)/2$, so
$a(C)=w(C)$. In (a) take all edges negative and $r=F_t(G,w)$.
In (b) take $r=2F_t(G,\sigma;w)$, so $2a_e\le2w_*\le r$.
The remaining requirements of \eqref{edgecond} follow from
\eqref{Ford} and \eqref{Fsig}. Apply Theorem~\ref{edge} and center a
clockwise half-open arc $I_v$ of length $w_v$ at each color, including
only the initial endpoint. Zero lengths give empty arcs.

In (a) adjacent arcs are disjoint. A point selects the vertices
whose arcs contain it. Weighting each independent set by the length
of the points selecting it gives cost $r$ and coverage $w_v$.

In (b) a point selects $v$ with label $+$ on $I_v$ and $-$ on
$I_v+r/2$. These arcs are disjoint since $w_v\le r/2$. On a negative
edge the two original arcs are disjoint, as are their antipodes.
On a positive edge each original arc misses the other's antipode.
Thus selected ends have opposite labels on negative edges and equal
labels on positive edges. The selected set is balanced. Half the
length of the points selecting each set gives cost $r/2$ and
coverage $w_v$.

\emph{Lower bounds.} Every cover costs at least $w_*$. An independent set contains at most one
end of an edge and at most $\frac12(|C|-1)$ vertices of an odd cycle $C$. Hence
$\chi_f(G,w)\ge w_u+w_v$ for every edge $uv$, and $\chi_f(G,w)\ge2w(C)/(|C|-1)$ for every odd cycle. A
balanced set contains at most $|C|-1$ vertices of a negative cycle $C$, and so $\fb(G,\sigma;w)\ge
w(C)/(|C|-1)$. For $t=2$ these are the terms of $F_2$. For $t=0$ there is no odd (or negative) cycle.
\end{proof}

For $t>0$ and $w=\one$, part (b) gives $\fb(G,\sigma)\le\ell/(\ell-2+2/t)$, where $\ell$ is the
negative girth. For ordinary graphs with two odd faces the equality in (a)
also follows from the theory of $t$-perfect graphs \cite{GS}.

\subsection{Sharpness on the wheels of DeVos}\label{sec:sharp}

This version of DeVos's construction
\cite[Section~7]{N} attains Corollary~\ref{chi} for every even
$t\ge4$ and infinitely many $\ell$. See also \cite{BKKW,HL}.

\begin{prop}\label{wheel}
Let $r\ge3$ be odd and let $a\ge1$ be an integer. Take a wheel whose rim has $r$
edges. Replace every edge of the rim by a path of length $a$ and every spoke by a path
of length $a(r-1)/2$. Choose the signs so that each of these paths has an odd number of negative
edges. The resulting signed graph has $t=r+1$ negative faces and negative girth $\ell=ar$, and
\[
 \chi_c=\frac{2\ell}{\ell-2+2/t}=\frac{2a(r+1)}{a(r+1)-2}.
\]
If $a$ is odd, the ordinary graph obtained from the same construction has the same
circular chromatic number, and its odd girth is $ar$.
\end{prop}

\begin{proof}
All faces are negative of length $ar$. Every cycle other than the
rim uses two spokes and at least one rim path, so has length at
least $ar$. Corollary~\ref{chi} gives the upper bound.

The outer face shares $a$ edges with each inner face. Consecutive
inner faces share $a(r-1)/2$ edges. A smaller circumference $\rho$ would give
$|h_e|\le1/2-1/\rho<1/(a(r+1))$. As in Lemma~\ref{facial}, the
entries of $D=2\bd h$ are odd. Their magnitudes are below
$2ar/(a(r+1))<2$, so each is $\pm1$. Two consecutive inner faces
have the same value because $r$ is odd. Their cut has $a(r+1)$
edges and must carry one unit, a contradiction.

For odd $a$ take all edges negative. Each rim path is negative and
all spokes have the same sign product. If positive, switch at the
hub to make each spoke negative.
\end{proof}

\section{Partial cancellation of odd faces}\label{sec:cancel}

Hu, Li and Wang \cite{HLW} use weighted transversals to meet all
odd cycles. We retain a chosen set of faces and use
Theorem~\ref{cover} on the graph obtained by merging the others.
The cost depends on the vertices needed to cover the deleted edges.

Let $G$ be a connected loopless plane graph with dual $H$. In the
ordinary case take all edges negative, let $T$ be the odd faces and
write $\chi(G,w)=\chi_f(G,w)$. In the signed case let $T$ be the
negative faces and write $\chi(G,w)=\fb(G,\sigma;w)$. In both cases
$F_s(w)$ denotes the corresponding expression \eqref{Ford} or
\eqref{Fsig} computed in the whole graph.

\subsection{Fractional joins and loads}

Let $Q$ be a set of faces with $|Q|$ even. A vector $x$ of nonnegative numbers $x_e$ is called a
\emph{fractional $Q$-join} if
\begin{equation}\label{fracjoin}
 x(\delta_H(S))\ge1\qquad\text{for every $S\subseteq V(H)$ with $|S\cap Q|$ odd.}
\end{equation}
The following is the $Q$-join dominant theorem in probabilistic form.

\begin{thm}[Edmonds and Johnson \cite{EJ}]\label{EJ}
The vector $x\ge0$ satisfies \eqref{fracjoin} if and only if there is a random
$Q$-join $J$ such that every edge $e$ belongs to $J$ with probability at most $x_e$.
\end{thm}

We regard $x$ as a function on the edges of $G$. Divide every $x_e$ between the two
ends of $e=uv$ in $G$,
\[
 x_e=x_{e,u}+x_{e,v},\qquad x_{e,u},x_{e,v}\ge0 .
\]
The \emph{load} at $v$ is $b_v=\sum_{e\ni v}x_{e,v}$.

\subsection{Charging a vertex once}

Fix any even set $R$ of faces and put $Q=T\triangle R$. Take an auxiliary
signature $\rho_Q$ whose negative edges form a dual $Q$-join.
Its negative faces are precisely $Q$. All such signatures give the
same cycle signs by Lemma~\ref{cyclecut}. Let $\mathcal B_Q$ consist
of the vertex sets balanced for $\rho_Q$. The bound $F_{|R|}$ always
uses the original graph and signature.

\begin{thm}[Partial cancellation]\label{single}
If a random $B\in\mathcal B_Q$ satisfies $w_v\le w'_v\Pr(v\in B)$
for every vertex, then $\chi(G,w)\le F_{|R|}(w')$.
\end{thm}
\begin{proof}
For each outcome switch $\rho_Q$ so that every edge of $G[B]$ is
positive. Its negative edges still form a dual $Q$-join. Remove
cycles from the join to obtain a forest $J$ with the same odd-degree
set. No primal edge of $J$ lies in $G[B]$.

Deleting these edges from $G$ leaves a connected graph, since a
nonempty primal cut in $J$ would contain a dual cycle. Each new
face corresponds to a component $K$ of the spanning forest
$(V(H),J)$. Its original sign is the product of the old face signs,
as each deleted edge occurs twice. Now $|K\cap Q|$ is even, so a
negative merged face contains an odd number of members of $R$.
There are at most $|R|$ such faces.

Apply Theorem~\ref{cover} to $G-J$ with demands $w'$. Its bound is at
most $F_{|R|}(w')$ because deletion creates no cycles. Intersect the
cover sets with $B$ and average over the outcomes. The intersections
are admissible in $G$ and give $v$ weight at least $w'_v\Pr(v\in B)$.
\end{proof}

For fixed $w'$ this probability condition is equivalent to
$\fb(G,\rho_Q;a)\le1$ with $a_v=w_v/w'_v$. When $w'_v=0$ require
$w_v=0$ and set $a_v=0$. Indeed, a cover of weight at most one can be
padded with the empty set to give a distribution. A sufficient condition using only edge loads follows.

\begin{thm}[Divided loads]\label{hybrid}
Let $x$ be a fractional $(T\triangle R)$-join for even $R$, divided
with loads $b_v$. If the vertex demands satisfy
\[
 w_v\le w'_v\max\{0,1-b_v\}\qquad\text{for every vertex $v$,}
\]
then $\chi(G,w)\le F_{|R|}(w')$.
\end{thm}

\begin{proof}
Take the random join $J$ of Theorem~\ref{EJ}. For each $e\in J$ choose
an end $v$ with probability $x_{e,v}/x_e$. Edges with $x_e=0$ never
occur. For the set $U$ of chosen ends,
\[
 \Pr(v\in U)\le \sum_{e\ni v,\, x_e>0}\Pr(e\in J)x_{e,v}/x_e\le b_v.
\]
The signature with negative edges $J$ is positive on $G-U$, so
$V\sm U\in\mathcal B_Q$. Apply Theorem~\ref{single}.
\end{proof}

Taking $R=T$ and $x=0$ recovers Theorem~\ref{cover}. Taking
$R=\varnothing$ cancels all negative faces. In general $R$ need
not be contained in $T$.

\topic{Full cancellation and vertex loads}
For ordinary coloring and $R=\varnothing$, \eqref{fracjoin}
describes the polyhedron
\[
 P_{\rm oc}(G)=\{x\ge0 : x(C)\ge1\text{ for every odd cycle }C\}.
\]
Indeed every odd cycle gives a dual $T$-cut, and every such cut
contains an odd cycle. The following version of the load argument
from \cite[Corollary~5.8]{JN} applies beyond the plane.

\begin{cor}\label{vertexloads}
Let $G$ be loopless and $P_{\rm oc}(G)$ integral. If a division of
$x\in P_{\rm oc}(G)$ has $b_v+2w_v/M\le1$ at every vertex for
some $M>0$, then $\chi_f(G,w)\le M$.
\end{cor}
\begin{proof}
This polyhedron is pointed and its recession cone is the nonnegative
orthant. Thus $x$ dominates a convex combination of its integral
vertices. Their supports meet every odd cycle, and choosing a support
from this combination gives edge probabilities at most $x_e$.
Select endpoints as in
Theorem~\ref{hybrid}. The complement of the selected set induces
a bipartite graph. Choosing one part uniformly gives an independent
set containing $v$ with probability at least $(1-b_v)/2$.
Scale the distribution by $M$.
\end{proof}
The least such bound is the infimum $L_G(w)$ of $M\ge0$ for which
there are nonnegative $Y_{e,v}$ satisfying
\[
 \sum_{e\ni v}Y_{e,v}+2w_v\le M,\qquad
 \sum_{e=uv\in C}(Y_{e,u}+Y_{e,v})\ge M\quad(C\text{ odd}).
\]
Indeed for $M>0$ divide the allocations by $M$. The zero demand
has value zero.

\subsection{The least possible load}

Return to a connected plane graph. For unit demands we minimize the largest load. For
$Q=T\triangle R$ let $\beta_R$ be the least number $b$ for which
some fractional $Q$-join has a division with all loads at most $b$. Let $L_R$ be the
least number of edges
in a $Q$-cut of $H$, with $L_T=\infty$ and $1/\infty=0$. Let
$\operatorname{mad}(G)$ be the maximum of $2|E(G[S])|/|S|$ over all nonempty $S\subseteq V(G)$.

We compare two ways of charging a vertex. Counting only whether it
is deleted gives the optimum
\begin{equation}\label{once}
 \min_{B\ {\rm random\ in}\ \mathcal B_Q}\max_v\Pr(v\notin B)
 =1-\frac1{\fb(G,\rho_Q)}
 =\max_{\mu}\ \min_{U:\,V\sm U\in\mathcal B_Q}\mu(U)
 \le\beta_R .
\end{equation}
Here $\fb(G,\rho_Q)$ denotes the value for unit demands, and $\mu$
ranges over probability measures on the vertices. Normalize an
optimal balanced cover to a distribution and conversely divide a
distribution by its minimum inclusion probability when positive.
This proves the first equality. Finite minimax gives the second. The proof of
Theorem~\ref{hybrid} gives the inequality.

\begin{prop}\label{load}
Counting every assigned edge gives
\begin{align}
 \beta_R&=\min_x\ \max_{\varnothing\ne S\subseteq V(G)}\frac{x(E(G[S]))}{|S|}
 \label{density}\\
 &=\max_\mu\ \min_J\ \sum_{e=uv\in J}\min\{\mu_u,\mu_v\}\
 \le\ \frac{\operatorname{mad}(G)}{2L_R},\label{minimax}
\end{align}
where $x$ runs over the fractional $Q$-joins, $J$ over the $Q$-joins of $H$, and $\mu$
over the probability distributions on $V(G)$. If $\beta_R<1$, then
$\chi(G,\one)\le F_{|R|}(\one)/(1-\beta_R)$.
\end{prop}
\begin{proof}
One may truncate each $x_e$ at one without violating \eqref{fracjoin}
or increasing any load. Thus a minimum exists by compactness.
For fixed $x$ we have to send the amount $x_e$ from every edge $e$ to its
two ends so that no vertex receives more than $b$. By the max-flow min-cut theorem this is possible
if and only if $x(E(G[S]))\le b|S|$ for every $S$. This proves
\eqref{density}. The vector with all $x_e=1/L_R$ is a fractional $Q$-join, and we get the
upper bound in \eqref{minimax}.

For the equality in \eqref{minimax}, one player chooses a $Q$-join
and assigns each edge to a primal end. The other chooses a vertex
and receives the number of edges assigned to it. A mixed strategy
of the first player gives a divided fractional join by taking
assignment probabilities. Its loads are the expected payments.
Conversely any division yields a mixed strategy with expected
payments at most its loads, by the random choice in the proof of
Theorem~\ref{hybrid}. Thus the game has value $\beta_R$. By minimax
we may first fix the second player's distribution $\mu$. An optimal
response assigns each selected edge to its cheaper end, giving the
stated minimum over $J$.

Finally apply Theorem~\ref{hybrid} with $w=\one$ and $w'=(1-\beta_R)^{-1}\one$.
\end{proof}

In the ordinary case with finite odd girth $\ell$ and $R=\varnothing$,
we have $L_\varnothing=\ell$ and $F_0(\one)=2$. Thus we recover
$\chi_f(G)\le4\ell/(2\ell-\operatorname{mad}(G))$ when the denominator
is positive \cite{HLW}. For unit demands
$L_G(\one)=2/(1-\beta_\varnothing)$ if $\beta_\varnothing<1$,
directly from Corollary~\ref{vertexloads} and its linear program.

\subsection{When the bounds are exact}

The inequality in \eqref{once} can be strict even for a graph
whose blocks are triangles.

\begin{ex}[Triangles with a common center]
Take $k\ge2$ triangles sharing only a center, with $R=\varnothing$. Each triangle
requires one unit of edge mass, so $\beta_\varnothing\ge k/(2k+1)$. Equality follows by
putting $1/(2k+1)$ at the center of each triangle and $k/(2k+1)$ at each of its other
vertices, using the two spokes. These are the only odd cycles. The uniform bound of
Proposition~\ref{load} is therefore $2(2k+1)/(k+1)$. Omit the center with probability
$1/3$, and otherwise omit one uniformly chosen outer vertex of each triangle. Every
vertex is omitted with probability $1/3$. The retained vertices induce a bipartite
graph. Thus Theorem~\ref{single} with $w^{\prime}=\tfrac32\one$ gives three, matching
the triangle lower bound.
\end{ex}

\begin{ex}[Uniform subdivisions]\label{uniform}
If each edge of $K_4$ is replaced by a path of odd length $m=2b+1$,
the resulting graph has
$\chi_f=(6m-2)/(3m-2)$ \cite[Proposition~6.7]{JN}.
For $m=1$ this is immediate. Otherwise an independent set containing
$j$ branch vertices has size at most $6b+j-\binom j2\le6b+1$,
since each path with both ends selected loses one internal choice.
Equality is attained for $j=1$. Dividing the order $6m-2$ by
$6b+1=3m-2$ gives the lower bound. For the reverse bound the odd
girth is $3m$ and the maximum average degree is $12m/(6m-2)$.
Indeed a densest subgraph has minimum degree at least two and so uses
whole paths. Subdivision changes an edge-to-vertex ratio $d$ into
$md/(1+(m-1)d)$, increasing in $d$. Apply the preceding bound.
\end{ex}

\begin{ex}[Three different optima]\label{threeopt}
Subdivide just the three rim edges of a plane $K_4$ twice each,
keeping the spokes from the hub $o$ \cite[Section~5.4]{JN}. Then
\[
 \chi_f(G)=5/2 < L_G(\one)=28/11 < \chi_c(G)=8/3 .
\]
The odd cycles are the three facial pentagons and the rim.
Give $o$ a load $1/14$ from each spoke and each other end $3/14$.
Give each internal rim vertex $3/14$ from its incident edge to
a branch vertex. Each pentagon receives one and the rim $18/14$.
Conversely in \eqref{minimax} put mass $2/14$ on each of the four
branch vertices and $1/14$ on each other vertex. Meeting all three
pentagons requires at least three rim edges, a spoke and a rim edge,
or two spokes. Hence $\beta_\varnothing=3/14$.

Label the rim paths $1\,4\,5\,2$, $1\,6\,7\,3$ and $2\,8\,9\,3$.
Assign the following color pairs to $o,1,\ldots,9$ in order.
\[
 12,\quad 34,\quad 35,\quad 45,\quad 15,\quad 24,\quad
 15,\quad 23,\quad 14,\quad 23.
\]
Adjacent pairs are disjoint. Weighting each color class by $1/2$
matches the pentagon lower bound.

In the dual every two-vertex shore has cut size eight. Half-unit
outflows of opposite signs on the two pairs can be routed with
edge bound $1/8$ by Lemma~\ref{feasible}, yielding $8/3$ by
integration. Smaller errors would force each of the four outflows
to be $\pm1/2$, since they are half-integers of magnitude below
$9/8$. The positive pair could not send one unit through eight edges.
\end{ex}

Keeping just two odd faces can improve on both extreme choices,
even if we optimize the auxiliary demands for full cancellation.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.06cm,y=.88cm]
\coordinate (p) at (-4,0); \coordinate (q) at (0,0); \coordinate (r) at (4,0);
\coordinate (x1) at (-2,1.55); \coordinate (x2) at (-2,-1.55);
\coordinate (y1) at (2,1.55); \coordinate (y2) at (2,-1.55);
\draw[neg] (p)--(x1)--(q)--(x2)--cycle (r)--(y1)--(q)--(y2)--cycle;
\draw[neg] (p) .. controls (-4,-3.65) and (4,-3.65) .. (r);
\foreach \i in {0,...,9}{
 \coordinate (c\i) at ({-1.96+.97*cos(18+36*\i)},{.83*sin(18+36*\i)});}
\draw[sea,line width=1pt] (q)--(c0)--(c1)--(c2)--(c3)--(c4)--(c5)--(c6)--(c7)--(c8)--(c9)--cycle;
\foreach \i in {0,...,9}{\node[circle,inner sep=1.3pt,fill=sea] at (c\i) {};}
\node[lab,sea] at (-1.98,0) {$C_{11}$};
\node[vx,label=left:$p$] at (p) {};
\node[vx,label=above:$q$] at (q) {};
\node[vx,label=right:$r$] at (r) {};
\foreach \i/\side in {1/above,2/below}{
 \node[vx,label=\side:$x_\i$] at (x\i) {};
 \node[vx,label=\side:$y_\i$] at (y\i) {};}
\node[slab] at (0,-1.74) {pentagon};
\node[slab] at (0,1.47) {outer pentagon};
\end{tikzpicture}
\caption{The graph of Example~\ref{strict}. If one edge of the $11$-cycle is
deleted, two odd faces merge, and the two pentagons are left.}
\label{fig:strict}
\end{figure}

\begin{ex}[Two surviving faces]\label{strict}
Embed $pr$ and the paths $p\,x_i\,q$, $q\,y_i\,r$ for $i=1,2$ as
in Figure~\ref{fig:strict}. Attach an $11$-cycle at $q$ inside one
quadrilateral. The odd faces are the two pentagons, the $11$-gon
and the surrounding face of length $15$. The odd cycles are the
$11$-cycle and the four pentagons $p\,x_i\,q\,y_j\,r$. For ordinary
unit demands, optimizing Theorem~\ref{hybrid} gives
\[
\begin{array}{c|ccc}
R & T \ (\text{all four odd faces}) & \varnothing & \text{the two pentagons}\\ \hline
\text{least bound for }\chi_f(G) & 20/7 & 18/7 & 5/2
\end{array}
\]
A pentagon forces $\chi_f(G)\ge5/2$, so the last bound is exact.

\emph{All four faces.} Since $w'\ge\one$ we have
$F_4(w')\ge F_4(\one)=20/7$, attained for $x=0$.

\emph{Two pentagons.} The two faces of $Q=T\triangle R$ share the
$11$-cycle. Choose one of its edges uniformly as the join. Write
the cycle as $q=v_0,v_1,\ldots,v_{10},v_{11}=q$. Allocate the
fraction $(11-i)/10$ of $x_{v_{i-1}v_i}=1/11$ to $v_i$ and the
rest to $v_{i-1}$. The load is zero at $q$ and
$((11-i)+i)/110=1/10$ at each $v_i$ for $1\le i\le10$.
Set $w'=10/9$ at these ten vertices and one elsewhere.
In $F_2(w')$ the edges give at most $20/9$, the $11$-cycle gives
$2(1+100/9)/10=109/45$ and each pentagon gives $5/2$.

\emph{No face.} Suppose that $w'$ and $x$ satisfy the hypothesis for $R=\varnothing$, and let $M=F_0(w')$. Then
$b_v\le1-1/w'_v$ for every $v$. For an edge $uv$ we have $w'_u+w'_v\le M$, and hence
\begin{equation}\label{pair}
 b_u+b_v\le2-\frac1{w'_u}-\frac1{w'_v}\le2-\frac4M .
\end{equation}
We take the average of the inequalities $x(C)\ge1$ over the four pentagons. The edge
$pr$ lies on all of them, and each of the eight edges at the $x_i$ and $y_i$ lies on
two. So each endpoint allocation is counted with coefficient at most one at $p,r$ and
at most $1/2$ elsewhere. This gives
\[
 1\le b_p+b_r+\tfrac12b_q+\tfrac12\sum_{i=1}^2(b_{x_i}+b_{y_i}).
\]
The right side is the average over the four pentagons of
\[
 \tfrac14(b_q+b_{x_i})+\tfrac34(b_{x_i}+b_p)+\tfrac14(b_p+b_r)+\tfrac34(b_r+b_{y_j})+\tfrac14(b_{y_j}+b_q).
\]
By \eqref{pair} we get $1\le\frac94(2-\frac4M)$, that is, $M\ge\frac{18}7$. To see that
$\frac{18}7$ is attained, let $x_{pr}=\frac49$, divided
equally. For $i=1,2$ let $px_i$ give $\frac29$ to $x_i$, let $ry_i$ give $\frac29$ to $y_i$, and let
$qx_i$ and $qy_i$ give $\frac1{18}$ to $q$. On the $11$-cycle we keep the previous choice.
Each pentagon receives $4/9+2(2/9+1/18)=1$ and the $11$-cycle
receives one, so $x$ meets every dual $T$-cut. No load exceeds $2/9$. So we may take
$w'=\frac97\one$, and $F_0(w')=\frac{18}7$.
\end{ex}

\begin{rem}[Splitting a demand]\label{splitdemand}
The comparison in Example~\ref{strict} concerns one application of
Theorem~\ref{hybrid}. With at most $|V(G)|$
summands full cancellation already yields the exact optimum in either
model. Indeed take a basic optimal fractional cover. At most $|V(G)|$
set weights are positive. Split $w$ among the corresponding sets $I$,
reducing their weighted indicators coordinatewise to remove any excess.
For the summand supported on $I$ of weight at most $\lambda$ at each
vertex, use $w'=\lambda\one_I$. Give value one to every edge with an
end outside $I$, allocating it outside $I$, and zero to the rest.
Every dual $T$-cut contains a negative cycle and $I$ contains none,
so this is a fractional $T$-join. Now $F_0(w')\le\lambda$ by
admissibility. Summing gives the claimed optimum.
\end{rem}

\section{Cut parity and homomorphisms to cycles}\label{sec:parity}

For odd $p\ge3$, odd girth $2p+1$ suffices for a planar graph to map to
$C_p$. For even $p\ge4$, negative girth $2p$ suffices for a signed
bipartite planar graph to map to $C_p^-$ \cite[Corollaries~5 and~6]{N}.
We lower each threshold by two under a bound on the number of exceptional
faces. The key observation is that a positive gap in a cut inequality
must often be at least two.

\subsection{The discrepancy has the parity of the cut}\label{sec:refine}

Let $G$ be a connected loopless plane graph of finite odd girth $\ell$
with $t$ odd faces. In the dual $H$, set $T=O(H)$ and choose the
signing $\varepsilon$ of Corollary~\ref{disc}. By \eqref{handshake},
the discrepancy $j=|\varepsilon(S)|$ satisfies
\begin{equation}\label{dj}
 d(S)\ge\frac{\ell tj}{2(t-1)},\qquad d(S)\equiv j\pmod2,\qquad
 d(S)\ge\ell\ \text{ if $j$ is odd}.
\end{equation}
For $1\le j\le t/2$ let $d_j$ be the smallest integer allowed by
\eqref{dj}. These are all the nonzero discrepancies to consider, since
$\varepsilon$ is balanced.

\begin{prop}[Parity refinement]\label{refined}
With the notation above,
\[
       \chi_c(G)\le\frac2{1-\mu},\qquad
       \mu=\max_{1\le j\le t/2}\frac j{d_j}.
\]
\end{prop}
\begin{proof}
Since $|\varepsilon(S)|\le\mu d(S)$ for every $S$, Lemma~\ref{feasible}
gives $h$ with $\bd h=\varepsilon/2$ and $|h_e|\le\mu/2$.
The increments $1/2+h_e$ have integral facial sums by parity.
Integrate modulo one along paths as in Lemma~\ref{facial}. Since
$\mu\le2(t-1)/(\ell t)<1$, the resulting phases give a circular
$2/(1-\mu)$-coloring.
\end{proof}

For a connected signed plane graph of negative girth $\ell\ge3$ with
$t>0$ negative faces the coloring bound still holds if we omit the
congruence in \eqref{dj}. A discrepancy of odd size still identifies
a $T$-cut, although this cut need not have odd size.

Table~\ref{tab:nine} shows how the refinement extends the guarantee
$\chi_c\le5/2$ from ten to sixteen odd faces at odd girth nine.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l*{9}{c}@{}}
\toprule
$t$ & $2$ & $4$ & $6$ & $8$ & $10$ & $12$ & $14$ & $16$ & $18$\\
\midrule
Corollary~\ref{chi} & $2.250$ & $2.400$ & $2.455$ & $2.483$ & $2.500$ & $2.512$ &
$2.520$ & $2.526$ & $2.531$\\
Proposition~\ref{refined} & $\frac94$ & $\frac{12}5$ & $\frac{17}7$ & $\frac{22}9$ &
$\frac52$ & $\frac52$ & $\frac52$ & $\frac52$ & $\frac{43}{17}$\\
\bottomrule
\end{tabular}
\caption{Upper bounds for $\chi_c$ of plane graphs of odd girth nine with $t$
odd faces. The first row is rounded.}
\label{tab:nine}
\end{table}

\begin{prop}[Four odd faces]\label{fourface}
Let $G$ be a connected plane graph of odd girth $\ell\ge3$ with four
odd faces. Put $m=\lceil2\ell/3\rceil$. Then $\chi_c(G)\le2m/(m-1)$,
with equality attainable for every odd $\ell\ge3$.
\end{prop}
\begin{proof}
For $t=4$ we have $d_1=\ell$ and $d_2=2m$, so $\mu=1/m$.

For equality, replace the three opposite edge pairs of a plane $K_4$
by paths of respective lengths $a,b,c$, using the same length on both
edges of a pair. Choose these lengths to differ by at most one and sum
to $\ell$. Each triangle becomes an $\ell$-cycle and the other cycles
are even. All four dual vertices have degree $\ell$, and every pair $S$
has $d(S)\le2\ell-2\min\{a,b,c\}=2m$.

A coloring at a smaller parameter would have $|h_e|<1/(2m)$. Each
entry of $D=2\bd h$ is odd and has magnitude less than
$\ell/m\le3/2$, hence equals $\pm1$. The entries sum to zero.
For the two positive faces $S$ this gives
$2=D(S)\le2\sum_{e\in\delta(S)}|h_e|<d(S)/m\le2$.
\end{proof}

For an individual graph, let $M$ be the largest of the three minimum
sizes of dual cuts separating one pair of odd faces from the other.
The least possible bound on $|h_e|$ with $\bd h=\varepsilon/2$ for
some balanced signing is $\eta=\max\{1/(2\ell),1/M\}$. Indeed, cuts
of discrepancy one have minimum size $\ell$ and those of discrepancy
two separate the two sign classes. Apply Lemma~\ref{feasible} and
optimize the pairing. Thus $\chi_c(G)\le2/(1-2\eta)$, with equality
if $M\ge2\ell$, since a shortest odd cycle requires $2\ell/(\ell-1)$.

\subsection{Homomorphisms to cycles}

For odd $p\ge3$ use the ordinary cycle $C_p$. For even $p\ge2$ the signed
cycle $C_p^-$ has just one negative edge, the closing edge.
Maps preserve signs after switching the source. The digon $C_2^-$
accepts every signed bipartite graph. We give the rounding in the standard
characterizations \cite[Lemmas~8 and~9]{N}, \cite{Zhu,NW}.

\begin{lem}\label{cycles}
\begin{enumerate}
\item For odd $p\ge3$, a loopless graph $G$ maps to $C_p$ if and
only if $\chi_c(G)\le2p/(p-1)$.
\item For even $p\ge4$, a signed bipartite graph $(G,\sigma)$ maps
to $C_p^-$ if and only if $\chi_c(G,\sigma)\le2p/(p-1)$.
\end{enumerate}
\end{lem}
\begin{proof}
At this parameter the tolerance in \eqref{coloring} is $1/(2p)$.

(a) Write $p=2k+1$ and let $x_v$ represent $p\theta(v)$ modulo $p$.
On each edge $uv$, $x_v-x_u\in[k,k+1]+p\Z$. The interval endpoints
are integral, so the same holds for $\lfloor x_v\rfloor-\lfloor
x_u\rfloor$. Thus $-2\lfloor x_v\rfloor$ gives labels differing by
$\pm1$ modulo $p$. Conversely, multiply cycle labels by $k/p$ to
obtain the phases.

(b) Let $x_v$ represent $2p\theta(v)$ modulo $2p$. Round it down
to the largest integer $z_v$ of the parity assigned to its side of
the bipartition. The losses lie in $[0,2)$, hence
$z_v-z_u-p\nu_e$ lies in $(-3,3)$ modulo $2p$. It is odd, so
\begin{equation}\label{even}
 z_v-z_u\equiv p\nu_e\pm1\pmod{2p}.
\end{equation}
Reduce modulo $2p$ and switch at vertices with $z_v\ge p$,
subtracting $p$ from their labels. This preserves \eqref{even}.
Now all labels lie between $0$ and $p-1$. Positive edges have
difference $\pm1$ and negative ones have difference $\pm(p-1)$.
Conversely, divide the target labels by $2p$ and undo the switches
by adding $1/2$ to the corresponding phases.
\end{proof}

Combining Lemmas~\ref{facial} and~\ref{cycles} gives the following
form of the cycle problem.

\begin{prop}\label{hom}
Let $G$ be a connected plane graph with dual $H$.
\begin{enumerate}
\item For odd $p\ge3$, $G$ maps to $C_p$ if and only if
$\D_p(H,O(H))\ne\varnothing$.
\item For even $p\ge4$ and $G$ bipartite with a signature $\sigma$,
$(G,\sigma)$ maps to $C_p^-$ if and only if $\D_p(H,T)\ne\varnothing$,
where $T$ is the set of negative faces.
\end{enumerate}
\end{prop}
\begin{proof}
A loop in (a) gives a dual cut of size one separating an odd number of
terminals, so neither condition holds. Otherwise the two lemmas apply
directly.

In fact, in (a) every feasible $D$ is realized by a coloring on $p$
equally spaced points. Take the orientation vector $g\in\{\pm1\}^{E(H)}$
of imbalance $pD$ from Lemma~\ref{modorient}. The increments
$1/2+g_e/(2p)$ integrate as in Lemma~\ref{facial}. They are multiples
of $1/p$, and taking the root color zero gives the assertion.
\end{proof}

\Needspace{14\baselineskip}
\begin{cor}[Few exceptional faces]\label{few}
Let $G$ be a connected plane graph.
\begin{enumerate}
\item For odd $p\ge3$, odd girth at least $2p-1$ and at most $2p+6$
odd faces imply $G\to C_p$. For $p=3$ we may allow fourteen odd faces.
\item For even $p\ge2$, odd girth at least $2p-1$ and at most $2p+4$
odd faces imply $\chi_c(G)\le2p/(p-1)$.
\item For even $p\ge4$ and $(G,\sigma)$ signed bipartite, negative
girth at least $2p-2$ and at most $p+2$ negative faces imply
$(G,\sigma)\to C_p^-$.
\end{enumerate}

More generally, (a) and (c) hold for a girth lower bound $c\ge2$
and $t>0$ exceptional faces whenever
\begin{equation}\label{range}
                  (2p-c)t<2p+8-\frac8t .
\end{equation}
Here girth and exceptional faces refer to odd cycles and odd faces
in (a), and to negative cycles and negative faces in (c).
\end{cor}

\begin{proof}
Take the dual $H$ and let $T$ be the negative faces, using the
all-negative signature in (a) and (b). If $T$ is empty take $D=0$.
Otherwise let $c$ be a lower bound on the negative girth. Every
$T$-cut has size at least $c$ by \eqref{girthcut}. Use the signing
of Corollary~\ref{disc}. For $j=|\varepsilon(S)|\le t/2$ we have
\[
     pj-d(S)\le\left(p-\frac{ct}{2(t-1)}\right)j .
\]
In (a) we have $T=O(H)$ and $p$ is odd. In (c) the degrees of $H$
and $p$ are even. Thus in both cases a positive gap is at least
two, which would imply
\[
     2\le \frac{t((2p-c)t-2p)}{4(t-1)} .
\]
This contradicts \eqref{range}. For $c=2p-1$ in (a) and $c=2p-2$
in (c), condition \eqref{range} follows by checking the two endpoints
of the respective intervals $[2,2p+6]$ and $[2,p+2]$ for the convex
function $(2p-c)t+8/t$. The additional case $p=3$, $t=14$ in (a)
uses the fourteen-vertex theorem \cite[Theorem~7.7]{Flow}. It gives
a balanced signing in $\D_3(H,O(H))$ whenever every odd cut has at
least five edges and $|O(H)|\le14$.

In (b) the coefficient of $j$ is at most $2/(2p+3)$ for
$t\le2p+4$. When $j$ is even the gap is even and at most
$2(p+2)/(2p+3)<2$. When $j$ is odd we have $j\le p+1$ because
$p+2$ is even, and the gap is less than one.

In all cases the signing belongs to $\D_p(H,T)$. Apply
Proposition~\ref{hom} in (a) and (c), and Lemma~\ref{facial} in (b).
In (a) the orientation in Lemma~\ref{modorient} gives the prescribed
facial sums in Corollary~\ref{intro:faces}.
\end{proof}

The next corollary counts the odd faces separately on the two sides
of a separating four-cycle.

\begin{cor}\label{separator}
Let a four-cycle separate a connected plane graph $G$ of odd girth at
least nine into two sides, each containing at most sixteen odd faces.
Suppose neither side contains a set of faces whose dual cut has size
nine and uses exactly two edges of the four-cycle. Then $G\to C_5$.
\end{cor}
\begin{proof}
The dual has minimum odd cut size at least nine. The separating
cycle gives a four-edge cut in $H=G^*$, with at most sixteen odd vertices on
either side. The gluing theorem \cite[Theorem~7.8(b)]{Flow} gives a
balanced signing in $\D_5(H,O(H))$ under precisely the stated
exclusion on nine-edge cuts. Apply Proposition~\ref{hom}.
\end{proof}

For $p=3$, Gr\"otzsch's theorem \cite{Gr} gives
a $3$-coloring without a face count. Up to fourteen odd faces,
Corollary~\ref{few}(a) and the construction in
Proposition~\ref{hom} give a $3$-coloring whose facial vector is
a balanced signing. For $p=4$ the unrestricted signed assertion
at negative girth six, conjectured in \cite{NRS}, fails \cite{NPW}.
Corollary~\ref{few}(c) forces at least eight negative faces in every plane embedding
of any connected counterexample.

\begin{prop}[Odd girth five]\label{girthfive}
For connected plane graphs of odd girth five with exactly $t$ odd
faces the maximum $\chi_c$ is $5/2$ for $t=2$, $8/3$ for $t=4$ and
$3$ for every even $t\ge6$.
\end{prop}
\begin{proof}
Use Corollary~\ref{chi} for $t=2$, Proposition~\ref{fourface} for
$t=4$, and Gr\"otzsch's theorem for the remaining upper bound.
For $t=6$ take the ordinary wheel of Proposition~\ref{wheel} with
$r=5$ and $a=1$. Inside a pentagonal face draw a length-four path
parallel to a boundary edge. This gives faces of lengths five and
eight. Repeat inside the eight-face to get lengths five and eleven.
The two steps add two odd faces, and every new cycle has length at
least five. The wheel remains as a subgraph forcing $\chi_c\ge3$,
and a pentagonal face remains for the next iteration.
\end{proof}

\topic{Removing long paths before counting faces}
In a circular $(a,b)$-coloring with integer labels modulo $a>2b>0$,
each step is an integer from $b$ to $a-b$. On a path of length $j$
their sums fill $[jb,j(a-b)]\cap\Z$. Thus a path with private interior
can be restored for every pair of labels exactly when
$j(a-2b)\ge a-1$. In particular the threshold for an odd cycle $C_p$
is $p-1$ edges, by taking $a=p$, $b=(p-1)/2$ and relabeling.

For example, start with a prism on two $2N$-cycles ($N\ge3$).
Replace two opposite edges of the first rim by paths of length
$\ell-3$ for odd $\ell\ge5$. On the other rim replace any even number
of edges, avoiding the two corresponding positions, by paths of even
length at least $\ell-1$. Each replacement makes one side face odd
and both rim lengths stay even. An odd cycle uses a replacement path
and at least three further edges, so the odd girth is $\ell$.
Delete the long paths on the second rim with their interiors. The
graph stays connected and the new face merges an even number of odd
faces with the inner face. Only two odd faces remain. Corollary~\ref{chi}
and Lemma~\ref{cycles} give a map to $C_\ell$, which extends over the
deleted paths. A facial $\ell$-cycle gives the reverse bounds, hence
$\chi_f=\chi_c=2\ell/(\ell-1)$ \cite[Proposition~6.4]{JN}.

\section{Six labels and balanced colorings}\label{sec:labels}

We now use the degree bound in place of the face count. Li and Wang's
theorem applies even off the plane. We first determine the possible multiplicities
for balanced covers, then return to cycle targets in
Section~\ref{sec:winding}.

\subsection{Six labels and the seven exceptions}

A \emph{six-label coloring} of $(G,\sigma)$ assigns $f(v)\in\Z/6$ to each
vertex so that on each edge $e$ from $u$ to $v$,
\begin{equation}\label{six}
 f(v)-f(u)=3\nu_e+y_e\quad\text{in }\Z/6,\qquad y_e\in\{0,1,-1\}.
\end{equation}
The \emph{error} $y_e$ is unique and changes sign under reversal.
On a positive edge the two labels are equal or consecutive on the
hexagon. On a negative edge this holds after replacing one label by
its antipode.

\begin{lem}\label{sixthree}
A signed graph has a six-label coloring if and only if it has a circular
$3$-coloring.
\end{lem}
\begin{proof}
Take $\theta=f/6$ in \eqref{coloring}. Conversely, represent
$6\theta(v)$ by $x_v$ modulo six. For each edge there is an integer
$k$ with $|x_v-x_u-3\nu_e-6k|\le1$. Taking floors preserves both
inequalities since the shifts are integral. Thus $f(v)=\lfloor x_v\rfloor$
modulo six works.
\end{proof}

Two signed graphs are \emph{switching isomorphic} if an isomorphism of
the underlying graphs identifies their signatures up to switching.
Let $\E$ consist of the seven graphs in Figure~\ref{fig:seven}, up to
switching isomorphism. We apply Li and Wang's result to $(G,-\sigma)$
because their circular coloring convention reverses all signs.
Switching at one vertex corresponds to adding three to its label.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.89]
% K
\begin{scope}[shift={(0,0)}]
\coordinate (0) at (90:1.15); \coordinate (1) at (210:1.15); \coordinate (2) at (330:1.15); \coordinate (3) at (0,0);
\draw[neg] (0)--(1)--(2)--cycle (3)--(0) (3)--(1) (3)--(2);
\foreach \v/\p in {0/above,1/below left,2/below right}{\node[sv,label={[slab]\p:\v}] at (\v) {};}
\node[sv] at (3) {}; \node[slab] at (.2,.16) {3};
\node[lab] at (0,-1.35) {$\gK$};
\end{scope}
% K circ
\begin{scope}[shift={(3.9,0)}]
\coordinate (0) at (90:1.15); \coordinate (1) at (0,0); \coordinate (2) at (210:1.15); \coordinate (3) at (330:1.15); \coordinate (4) at (0,-.575);
\draw[neg] (0)--(2)--(4) (3)--(0) (1)--(0) (1)--(2) (1)--(3);
\draw[plus] (3)--(4);
\foreach \v/\p in {0/above,2/below left,3/below right,4/below}{\node[sv,label={[slab]\p:\v}] at (\v) {};}
\node[sv] at (1) {}; \node[slab] at (.2,.16) {1};
\node[lab] at (0,-1.35) {$\gKs$};
\end{scope}
% D
\begin{scope}[shift={(8.0,.05)}]
\coordinate (0) at (-1,1); \coordinate (1) at (-1.5,0); \coordinate (2) at (-.5,0); \coordinate (3) at (-1,-1);
\coordinate (4) at (1,1); \coordinate (5) at (.5,0); \coordinate (6) at (1.5,0); \coordinate (7) at (1,-1);
\draw[neg] (0)--(1)--(3)--(2)--cycle (1)--(2) (4)--(5)--(7)--(6)--cycle (5)--(6) (3)--(7);
\draw[plus] (0)--(4);
\foreach \v/\p in {0/above,1/left,2/right,3/below,4/above,5/left,6/right,7/below}{\node[sv,label={[slab]\p:\v}] at (\v) {};}
\node[lab] at (0,-1.4) {$\gD$};
\end{scope}
% W
\begin{scope}[shift={(12.3,.05)}]
\foreach \i in {0,...,7}{\coordinate (\i) at ({157.5-45*\i}:1.15);}
\draw[neg] (0)--(1)--(2)--(3)--(4)--(5)--(6)--(7)--cycle (0)--(2) (4)--(6) (1)--(5);
\draw[plus] (3)--(7);
\foreach \i [evaluate=\i as \a using {157.5-45*\i}] in {0,...,7}{\node[sv,label={[slab]\a:\i}] at (\i) {};}
\node[lab] at (0,-1.6) {$\gW$};
\end{scope}
% T prism
\begin{scope}[shift={(1.4,-3.9)}]
\coordinate (0) at (90:1.3); \coordinate (1) at (210:1.3); \coordinate (2) at (330:1.3);
\coordinate (3) at (90:.5); \coordinate (4) at (210:.5); \coordinate (5) at (330:.5);
\draw[neg] (0)--(1)--(2)--cycle (3)--(4) (3)--(5) (1)--(4) (2)--(5);
\draw[plus] (0)--(3) (4)--(5);
\foreach \v/\p in {0/above,1/below left,2/below right}{\node[sv,label={[slab]\p:\v}] at (\v) {};}
\node[sv] at (3) {}; \node[sv] at (4) {}; \node[sv] at (5) {};
\node[slab] at (.2,.62) {3}; \node[slab] at (-.6,-.1) {4}; \node[slab] at (.6,-.1) {5};
\node[lab] at (0,-1.5) {$\gT$};
\end{scope}
% Q
\begin{scope}[shift={(6.2,-3.9)}]
\coordinate (0) at (-1.15,1.15); \coordinate (1) at (1.15,1.15); \coordinate (2) at (1.15,-1.15); \coordinate (3) at (-1.15,-1.15);
\coordinate (4) at (-.5,.5); \coordinate (5) at (.5,.5); \coordinate (6) at (.5,-.5); \coordinate (7) at (-.5,-.5);
\draw[neg] (0)--(1)--(2) (3)--(0) (4)--(5) (6)--(7)--(4) (1)--(5) (2)--(6) (3)--(7);
\draw[plus] (0)--(4) (5)--(6) (2)--(3);
\foreach \v/\p in {0/above left,1/above right,2/below right,3/below left}{\node[sv,label={[slab]\p:\v}] at (\v) {};}
\foreach \v in {4,...,7}{\node[sv] at (\v) {};}
\node[slab] at (-.3,.3) {4}; \node[slab] at (.3,.3) {5}; \node[slab] at (.3,-.3) {6}; \node[slab] at (-.3,-.3) {7};
\node[lab] at (0,-1.62) {$\gQ$};
\end{scope}
% P
\begin{scope}[shift={(11.2,-3.9)}]
\foreach \i in {0,...,4}{\coordinate (\i) at ({90-72*\i}:1.4);}
\foreach \i [evaluate=\i as \a using {90-72*(\i-5)}] in {5,...,9}{\coordinate (\i) at (\a:.7);}
\draw[neg] (0)--(1)--(2)--(3)--(4)--cycle (0)--(5) (1)--(6) (2)--(7) (3)--(8) (4)--(9);
\draw[plus] (5)--(7)--(9)--(6)--(8)--cycle;
\foreach \i [evaluate=\i as \a using {90-72*\i}] in {0,...,4}{\node[sv,label={[slab]\a:\i}] at (\i) {};}
\foreach \i in {5,...,9}{\node[sv] at (\i) {};}
\node[slab] at (.18,.82) {5}; \node[slab] at (.78,.38) {6}; \node[slab] at (.6,-.45) {7}; \node[slab] at (-.6,-.45) {8}; \node[slab] at (-.78,.38) {9};
\node[lab] at (0,-1.62) {$\gP$};
\end{scope}
\end{tikzpicture}
\caption{The family $\E$, adapted from \cite[Figure~1]{LW} by reversing
the signs. Thin edges are negative and thick edges positive. Crossings
without a dot are not vertices.}
\label{fig:seven}
\end{figure}

\begin{thm}[Li and Wang {\cite[Theorem~1.2]{LW}}]\label{LW}
A simple signed graph of maximum degree at most three has a six-label
coloring if and only if
it contains no member of $\E$ as a subgraph.
\end{thm}

A \emph{block} is a maximal connected subgraph without a cut vertex.
In a simple subcubic graph every copy of a member of $\E$ is a block.
Indeed, every cubic copy is a component. In $\gKs$ only vertex $4$
has room for an extra edge, necessarily a bridge. Thus it suffices to
look for exceptional blocks.

\subsection{An exact criterion for balanced colorings}

By the switching characterization in Section~\ref{sec:signed}, a
vertex set is balanced precisely when signs $s_v=\pm1$ on it satisfy
$s_us_v=\sigma(uv)$ on every induced edge. A \emph{balanced $(a,b)$-coloring} is a family of $a$ balanced
sets covering each vertex exactly $b$ times. Repetitions are allowed,
and excess memberships may be deleted. Write
$\fb(G,\sigma)=\fb(G,\sigma;\one)$ as in Section~\ref{sec:covers}.

\begin{thm}[Balanced colorings at and above $3/2$]\label{palette}
For a simple signed subcubic graph put
\[
 \lambda(\gK)=2,\qquad\lambda(\gKs)=\tfrac53,\qquad
 \lambda(\gD)=\lambda(\gW)=\lambda(\gQ)=\tfrac85 .
\]
Let $\lambda$ be the maximum of $3/2$ and the displayed values for
types occurring as blocks. Then
$\max\{3/2,\fb(G,\sigma)\}=\lambda$.
For positive integers $a,b$ with $a/b\ge3/2$, a balanced
$(a,b)$-coloring exists if and only if $a\ge\lambda b$.
\end{thm}

\begin{proof}
\step{Covers}
Given six labels, put $S_i=\{v:f(v)\not\equiv i\pmod3\}$ for
$i=0,1,2$. For $S_0$ the allowed labels split into $\{1,2\}$ and
$\{4,5\}$. By \eqref{six}, edges within either pair are positive and
edges between the pairs are negative. Thus $S_0$ is balanced,
and translation proves the same for $S_1,S_2$. Each vertex belongs
to two of the three sets.

This gives a $(3,2)$-coloring for every block outside $\E$ by
Theorem~\ref{LW}. Table~\ref{covers} supplies the remaining covers,
including $(3,2)$-colorings for $\gT$ and $\gP$. For each set one can
check $s_v=\sigma(uv)s_u$ by propagation. In the three $(8,5)$ rows
the first five sets already cover every vertex at least three times.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}clcl@{}}
\toprule
Block & Positive edges & $(a,b)$ & Balanced sets\\
\midrule
$\gK$ & --- & $(2,1)$ & $12,\ 03$\\
$\gKs$ & $34$ & $(5,3)$ & $023,\ 123,\ 014,\ 014,\ 234$\\
$\gD$ & $04$ & $(8,5)$ & $01345,\ 01356,\ 02357,\ 02467,\ 12467,\ 02356,\ 12467,\ 13457$\\
$\gW$ & $37$ & $(8,5)$ & $01345,\ 01345,\ 02467,\ 02567,\ 12367,\ 03567,\ 12346,\ 12457$\\
$\gQ$ & $04,56,23$ & $(8,5)$ & $01246,\ 01246,\ 01357,\ 03567,\ 23457,\ 03567,\ 12346,\ 12457$\\
$\gT$ & $03,45$ & $(3,2)$ & $0234,\ 1235,\ 0145$\\
$\gP$ & $57,79,96,68,85$ & $(3,2)$ & $345678,\ 0124689,\ 0123579$\\
\bottomrule
\end{tabular}
\caption{Balanced sets in Figure~\ref{fig:seven}. Each string in the last column
denotes a vertex set. Repetitions count separately.}
\label{graphs}\label{covers}
\end{table}

\step{Lower bounds}
If every balanced set of a block on $n$ vertices has size at most
$\alpha$, summing the unit coverage requirements gives
$\fb\ge n/\alpha$ on the whole graph. Every triple in $\gK$ is a
negative triangle. In $\gKs$, deleting one vertex leaves at least
one of the negative cycles $012,013,0243,1243$. Thus the first two
lower bounds are $2$ and $5/3$. In each of the next three graphs
every deletion of two vertices leaves a negative cycle.
\begin{itemize}
\item In $\gD$ hitting all four triangles requires one deletion from
$\{1,2\}$ and one from $\{5,6\}$. The remaining six-cycle has just one
positive edge, $04$.
\item In $\gW$ we must hit the triangles $012$ and $456$. The negative
squares $0237$ and $3467$ exclude deleting $1$ and $5$, respectively.
For the remaining deletion pairs $06,24,26,04$, negative cycles survive
in the respective cyclic orders $12345,01567,015437,123765$.
\item In $\gQ$ all six facial squares are negative. Two vertices
meeting all six must be antipodal. The remaining six-cycle bounds the
union of the three faces at one deleted vertex, so its sign is $(-1)^3$.
\end{itemize}
This proves the lower bound $8/5$ in each case.

\step{Integer multiplicities}
Every block admits a $(2,1)$-coloring. In a bipartition minimizing
the number of internal edges, no vertex has two neighbors on its own
side, since moving it would improve the partition. Both sides thus
induce forests. For a block of ratio $\lambda_X$ in the displayed list,
or of assigned ratio $3/2$ otherwise, repeat the cover for that ratio
and supply the remaining multiplicity as follows.
\[
\begin{array}{c|c|c|c}
 \lambda_X &\text{cover repeated}&\text{positive remainders}&
 \text{additional sets, respectively}\\ \hline
 2&(2,1)&\text{none}&\text{none}\\
 5/3&(5,3)&1,2&2,4\\
 8/5&(8,5)&1,2,3,4&2,4,5,7\\
 3/2&(3,2)&1&2
\end{array}
\]
Remainders one and two use copies of $(2,1)$. For three use the
first five sets of the corresponding $(8,5)$ row and for four add
a $(2,1)$-coloring to them. The total is $\lceil\lambda_X b\rceil$.

Pad each block with empty sets to reach $a\ge\lambda b$ and trim to
exact multiplicity $b$. Attach blocks successively in each component,
permuting their $a$ sets to agree on the $b$ indices covering the shared
vertex. Unions of corresponding sets stay balanced since each cycle
lies in a single block. This proves sufficiency. Taking $b$ a common
multiple of the denominators and giving each set weight $1/b$ gives
$\fb\le\lambda$. Conversely any $(a,b)$-coloring gives a cover of cost
$a/b$, so the lower bounds prove both assertions.
\end{proof}

\Needspace{9\baselineskip}
\begin{cor}\label{hu}
For simple signed subcubic graphs the following hold.
\begin{enumerate}
\item Without blocks of types $\gK,\gKs$ there is a balanced
$(8,5)$-coloring.
\item The subgraph-minimal graphs with $\fb=5/3$ are of type $\gKs$.
Those with $\fb=8/5$ are of types $\gD,\gW,\gQ$.
\item Negative girth at least five implies a balanced $(3,2)$-coloring.
\end{enumerate}
\end{cor}
\begin{proof}
Apply Theorem~\ref{palette}. For minimality, a proper subgraph of
any of the three bridgeless cubic exceptions on eight vertices
can contain neither a cubic exception nor $\gKs$, by the block
observation. In $\gKs$ the four degree-three vertices do not span a
$K_4$. For (c), the five obstructions have negative triangles or squares.
\end{proof}

Part (a) proves the componentwise, switching-invariant form of
Conjecture~18 of Hu et al.\ \cite{Hu}, where $\widehat K_4^\bullet$ is the block $\gKs$
obtained by replacing one edge of the all-negative $K_4$ by two edges of opposite
signs. For disconnected graphs one must exclude $\gK$ as a
component. Part (b) answers the two finiteness questions in the same
paper. At negative girth five, (c) improves the unit-demand bound of
Theorem~\ref{cover}(b) for more than six negative faces and requires
no planarity.

\section{Winding numbers and subdivided graphs}\label{sec:winding}

A six-label coloring prescribes a real sum of errors on each cycle.
Subdividing the edges allows these sums to be distributed over more
edges. We determine exactly when they can all be retained.

\subsection{Strings and winding numbers}\label{sec:strings}

An \emph{expansion} $G$ of a simple graph $K$ replaces each edge $e$ by a
path $P_e$ of length at least one, with new internal vertices distinct
for different edges. Call $K$ the \emph{skeleton} and its paths in $G$
the \emph{strings}. Give $e$ the product of the signs on $P_e$. Thus
$\nu_e\equiv |P_e|\pmod2$ if $G$ is all-negative. For a cycle $C$ of
$K$ with expansion $\widetilde C$ put
\[
 m(C)=|E(C)|,\qquad L(C)=|E(\widetilde C)|=\sum_{e\in C}|P_e|,
 \qquad \nu(C)=\sum_{e\in C}\nu_e .
\]
For a six-label coloring $f$ of $K$ with errors $y_e$, define the
\emph{winding number} in a chosen traversal by
\begin{equation}\label{wind}
 W(C)=\tfrac13\sum_{e\in C}y_e .
\end{equation}
Take the errors in the direction of traversal, so reversal negates
$W(C)$. The same definition applies to closed walks. Summing \eqref{six}
gives $\sum y_e\equiv-3\nu(C)\pmod6$. If $m_f(C)$ is the number of
nonzero errors on the cycle, then
\begin{equation}\label{windpar}
 W(C)\in\Z,\qquad W(C)\equiv\nu(C)\pmod2,\qquad
 |W(C)|\le m_f(C)/3\le m(C)/3 .
\end{equation}
Write $\wmax(C)$ for the largest nonnegative integer of parity
$\nu(C)$ at most $m(C)/3$. This bound is independent of the coloring.
The total error of $f/6$ on $C$ is $W(C)/2$.

\subsection{The winding criterion}

Give each edge $a=uv$ of $G$ a tolerance $b_a\ge0$ and ask for phases
$\theta\colon V(G)\to\RZ$ with
\begin{equation}\label{tolerance}
 \norm{\theta(v)-\theta(u)-\tfrac12\nu_a}\le b_a .
\end{equation}
Write $b(P)=\sum_{a\in P}b_a$. We say that a solution \emph{preserves
the winding numbers} of $f$ if the differences in \eqref{tolerance}
have real representatives $h_a\in[-b_a,b_a]$, negated on reversal,
such that $\sum_{a\in\widetilde C}h_a=W(C)/2$ for every cycle $C$.
The choice of representatives matters when a tolerance is at least
$1/2$. The old vertices may change their phases, as in
Figure~\ref{fig:winding}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}[shift={(-3.6,0)}]
\coordinate (a) at (90:1.35); \coordinate (b) at (210:1.35); \coordinate (c) at (330:1.35);
\draw[neg] (a)-- node[slab,left=2pt] {$y=1$} (b);
\draw[plus] (b)-- node[slab,below=2pt,ink] {$y=1$} (c);
\draw[plus] (c)-- node[slab,right=2pt,ink] {$y=1$} (a);
\node[vx,label={[lab]above:$0$}] at (a) {};
\node[vx,label={[lab]below left:$4$}] at (b) {};
\node[vx,label={[lab]below right:$5$}] at (c) {};
\node[lab] at (0,-1.75) {$f$ on $C$, \ $W(C)=1$};
\end{scope}
\draw[->,ink] (-.9,.1)--(.4,.1);
\begin{scope}[shift={(3.4,0)}]
\coordinate (a) at (90:1.35); \coordinate (b) at (210:1.35); \coordinate (c) at (330:1.35);
\coordinate (bc) at (270:.95); \coordinate (ca) at (30:.95);
\draw[neg] (a)--(b)--(bc)--(c)--(ca)--cycle;
\foreach \v in {a,b,c}{\node[vx] at (\v) {};}
\foreach \v in {bc,ca}{\node[circle,inner sep=1.4pt,draw=ink,fill=white] at (\v) {};}
\node[lab,above] at (a) {$0$};
\node[lab,below left] at (b) {$\frac35$};
\node[lab,below] at (bc) {$\frac15$};
\node[lab,below right] at (c) {$\frac45$};
\node[lab,right] at (ca) {$\frac25$};
\node[lab] at (0,-1.75) {$\theta$ on $\widetilde C$};
\end{scope}
\end{tikzpicture}
\caption{Traverse each cycle starting at the top and going first to
the lower left. On the triangle the thin edge is negative and the
two thick edges positive. Replacing each positive edge by two negative
ones distributes the error $1/2$ over five edges. The phases on the right
advance by $3/5$ modulo one, giving a map to $C_5$ by Lemma~\ref{cycles}.}
\label{fig:winding}
\end{figure}

\begin{thm}[Winding criterion]\label{winding}
For a six-label coloring $f$ of $K$ the following are equivalent.
\begin{enumerate}
\item There are real $x_v$ on $V(K)$ with
\begin{equation}\label{potential}
 \bigl|\tfrac16y_e+x_v-x_u\bigr|\le b(P_e)\qquad(e=uv\in E(K)).
\end{equation}
\item Every cycle $C$ of $K$ satisfies $|W(C)|\le2b(\widetilde C)$.
\item There is a solution of \eqref{tolerance} preserving the winding
numbers of $f$.
\end{enumerate}
The solution in \textup{(c)} can use $\theta(v)=f(v)/6+x_v$ on $V(K)$
for any choice in \textup{(a)}.
\end{thm}
\begin{proof}
Condition (c) implies (b) by summing the absolute error bounds.
For (b) to imply (a), write the two inequalities for $e=uv$ as
\[
 x_v\le x_u+b(P_e)-y_e/6,\qquad x_u\le x_v+b(P_e)+y_e/6 .
\]
Give the two opposite arcs these respective lengths. An immediate
return has length $2b(P_e)\ge0$. Every longer simple directed cycle
has length $b(\widetilde C)-W(C)/2\ge0$ in its direction of traversal.
Thus there is no negative directed cycle. Shortest distances from an
added source with an arc of length zero to every vertex satisfy the
inequalities.

Finally assume (a). On a string $P_e$ from $u$ to $v$, write
$y_e/6+x_v-x_u$ as a sum of $h_a\in[-b_a,b_a]$ over its edges.
This is possible because these intervals sum to $[-b(P_e),b(P_e)]$.
Starting at $f(u)/6+x_u$, increase the phase by $\nu_a/2+h_a$ on each
edge. The sign product rule and \eqref{six} give $f(v)/6+x_v$ at the
other end, and the $x$ terms cancel around every cycle. This proves (c).
\end{proof}

Failure of (b) rules out the prescribed winding. Other windings may
still work. Replacing $|W(C)|$ by $\wmax(C)$ gives a sufficient test
for all colorings. On a single cycle this bound is sharp. For any
integer $j$ of the required parity with $|j|\le m(C)/3$, choose errors $0,\pm1$ summing
to $3j$. Their increments in \eqref{six} close modulo six.

\begin{cor}[Weighted bounds]\label{windweights}
For an expansion $G$ and a six-label coloring of $K$, put
$M_C=L(C)-|W(C)|$. For $r>0$, edge demands are feasible in
\eqref{demand} if
\[
 r\ge 2a_e\quad(e\in E(G)),\qquad
 r M_C\ge 2a(\widetilde C)\quad(C\text{ a cycle of }K).
\]
For nonnegative vertex demands this gives
\begin{align*}
 \fb(G,\sigma;w)&\le\max\{w_*,\ \max_C w(\widetilde C)/M_C\},\\
 \chi_f(G,w)&\le\max\{w_*,\ \max_{uv\in E(G)}(w_u+w_v),\
              \max_C 2w(\widetilde C)/M_C\}
              \qquad\text{if $G$ is all-negative}.
\end{align*}
The maxima include all cycles, even positive ones. Empty terms are omitted.
\end{cor}
\begin{proof}
Take $b_e=1/2-a_e/r$ in Theorem~\ref{winding}. For the fractional
bounds we may assume $w\ne0$. Put $a_{uv}=(w_u+w_v)/2$, so that
$a(\widetilde C)=w(\widetilde C)$. Apply the arc constructions of
Theorem~\ref{cover} with circumference twice the proposed balanced
cost or equal to the proposed ordinary cost. Neither construction
requires planarity.
\end{proof}

\subsection{Cycle targets without a face count}

For $r=2p/(p-1)$ the tolerance in \eqref{coloring} is $1/(2p)$.
The winding criterion becomes
\begin{equation}\label{pW}
 L(C)\ge p\,|W(C)|\qquad(C\text{ a cycle of }K).
\end{equation}

\begin{thm}\label{targets}
Let $G$ be a connected plane expansion of a simple subcubic skeleton
$K$. Consider either of the following cases.
\begin{enumerate}
\item $p\ge3$ is odd, $G$ is all-negative and has odd girth at least
$2p-1$. The target is $C_p$.
\item $p\ge4$ is even, $G$ is signed bipartite and has negative girth
at least $2p-2$. The target is $C_p^-$.
\end{enumerate}
It suffices for a map to the target that every block of $K$ outside
$\E$ satisfy
\begin{equation}\label{univ}
 L(C)\ge p\,\wmax(C)\qquad\text{for all its cycles}.
\end{equation}
In each such block one may replace $\wmax(C)$ by $|W(C)|$ throughout
for any single six-label coloring of that block.
\end{thm}
\begin{proof}
Outside $\E$, Theorems~\ref{LW} and~\ref{winding} give the required
phases. An exceptional planar block has at most eight vertices since
the Petersen graph is nonplanar. By Euler's formula and subcubicity
it has at most $2+8/2=6$ faces, unchanged by subdivision. Its expansion
inherits the girth bound and maps to the target by Corollary~\ref{few},
since $2p+6$ in (a) and $p+2$ in (b) are at least six.
Lemma~\ref{cycles} supplies phases on these blocks as well. Add
constants to agree at cut vertices and apply the same lemma to $G$.
\end{proof}

In particular $3L(C)\ge p\,m(C)$ on each cycle suffices.
In case (a) with $3\mid p$, lengths at least $p/3$ suffice.
If $p$ is odd and $3\nmid p$, write $p=3a+b$ with $b\in\{1,2\}$. Suppose every string has length at least
$a$ and each cycle contains at most $2(3-b)+1$ strings of length $a$.
Writing $W=\wmax(C)$ gives $L\ge(a+1)m-2(3-b)-1\ge pW-1$ for
$W\ge2$. Since $L\equiv pW\pmod2$ in case (a), this gives \eqref{univ}.
For $W=1$ use odd girth, and $W=0$ is immediate.

\begin{cor}\label{threedirect}
In case \textup{(a)} with $p=5$, at most three strings of length one
on each cycle suffice for a map to $C_5$.
\end{cor}

\subsection{Which facial vectors survive subdivision?}

Let $G$ be a connected plane expansion of $K$, with duals $H=G^*$
and $J=K^*$. Subdivision preserves the faces and their signs, so both
duals have the same terminals $T$. It replaces the edge dual to $e$ in $J$
by a bundle of $|P_e|$ edges in $H$. For six labels $f$ on $K$ the
facial vector $D=\bd y/3$ of $f/6$ records the winding of each facial
walk with its face on the left.

\begin{thm}[Common facial vectors]\label{common}
For an integer $p\ge2$ a circular $2p/(p-1)$-coloring of $G$ preserving
the winding numbers of $f$ exists exactly when $D\in\D_p(H,T)$. The
facial vectors of the six-label colorings of $K$ admitting such a lift
are precisely
\begin{equation}\label{intersect}
 \D_3(J,T)\cap\D_p(H,T).
\end{equation}
\end{thm}
\begin{proof}
For each cycle $C$ of $K$ with faces $S$ on its left,
Lemma~\ref{cyclecut}(a) gives $D(S)=W(C)$ and $d_H(S)=L(C)$.
Thus membership in $\D_p(H,T)$ gives \eqref{pW} and a lift by
Theorem~\ref{winding}. Conversely, preserving cycle sums preserves
each facial sum, since a facial walk decomposes into cycles and
canceling edge pairs. The lift therefore has facial vector $D$, so
Lemma~\ref{facial} gives the required membership. The same lemma on
$K$ gives $\D_3(J,T)$ as the set of all possible vectors at three.
Its construction uses errors $0,\pm1/6$. With the root phase zero
all phases are multiples of $1/6$, hence come from six labels.
\end{proof}

For an ordinary expansion and odd $p\ge3$ it suffices that $\D_p(H,T)$
be nonempty by Proposition~\ref{hom}. To see when every such vector
can be obtained from the skeleton, suppose
$L(C)<p(\wmax(C)+2)$ on every cycle. Then $|D(S)|\le L(C)/p$ on
the corresponding shore, with parity $\nu(C)$, so
$|D(S)|\le\wmax(C)\le m(C)/3$. Decomposing an arbitrary dual cut
into cycles by Lemma~\ref{cyclecut}(b) gives the cut inequalities
on $J$, hence $D\in\D_3(J,T)$.

\begin{prop}\label{shortfaces}
Let $H$ be the dual of a connected signed plane graph $G$ with negative
faces $T$, and let $D\in\D_p(H,T)$. If faces in $T$ have length less
than $3p$ and all others less than $2p$, then $D$ is a balanced signing
of $T$. Hence $H$ has $p$ edge-disjoint oriented $T$-joins of common
boundary $D$.
\end{prop}
\begin{proof}
For a face $F$, $p|D(F)|\le d_H(\{F\})\le |F|$. By parity $|D(F)|$
is one on $T$ and zero elsewhere. Use $D(V(H))=0$ and
Lemma~\ref{joins}.
\end{proof}

\subsection{Counting six-label colorings by dual flows}\label{sec:count}

A six-label coloring and its error vector determine one another up
to a constant. We count the error vectors in the plane. For an edge
vector $x\in\{0,\pm1\}^E$ write $\supp x=\{e:x_e\ne0\}$. Then
\begin{equation}\label{suppar}
 \bd x\equiv\one_{O(\supp x)}\pmod2 .
\end{equation}

Let $K$ be a connected plane graph, $H=K^*$, and $T$ an even set
of vertices of $H$. Make the edges of $K$ dual to a $T$-join negative
and the rest positive. By \eqref{facesum} the negative faces are
exactly $T$. The signature $\sigma_T$ is unique up to switching,
since the symmetric difference of two joins is Eulerian in $H$ and
hence a cut in $K$.

\begin{thm}\label{dualthree}
The following numbers are equal.
\begin{enumerate}
\item The number of $x\in\{0,\pm1\}^{E(H)}$ with $\bd x\equiv0\pmod3$
and $O(\supp x)=T$.
\item One sixth of the number of six-label colorings of $(K,\sigma_T)$.
\item The coefficient of $\prod_{v\in T}z_v^3$ in
\[
 \prod_{e=uv\in E(H)}(1+z_uz_v^{-1}+z_vz_u^{-1})
 \quad\text{in }\Z[z_v:v\in V(H)]/(z_v^6-1:v\in V(H)).
\]
\end{enumerate}
If $K$ is simple and subcubic, these numbers are positive exactly
when $(K,\sigma_T)$ has no block in $\E$.
\end{thm}
\begin{proof}
By \eqref{suppar}, the conditions in (a) say precisely that
\begin{equation}\label{mod6}
                     \bd x\equiv3\one_T\pmod6 .
\end{equation}
Each choice of terms in (c) contributes the monomial with exponent
vector $\bd x$ reduced modulo six. A loop gives three choices with
the same exponent. Thus (a) and (c) agree.

Write $\nu$ for the negative-edge indicator and orient dual edges
as in \eqref{facesum}. The increments $3\nu+x$ sum to zero modulo
six around every face exactly when \eqref{mod6} holds, since
$\bd\nu\equiv\one_T\pmod2$. By Lemma~\ref{cyclecut}(a), valid also
in $\Z/6$, these increments then integrate to a six-label coloring
with errors $x$. There are six choices of the label at a root and
no further freedom. The positivity criterion is Theorem~\ref{LW}.
\end{proof}

\begin{cor}\label{universal}
Let $K$ be simple and subcubic. Every even $T$ is realizable in
Theorem~\ref{dualthree}(a) if and only if no block of $K$ is the
underlying graph of a member of $\E$. This holds in particular
when $K$ is bridgeless and cubic on at least ten vertices.
For any realizable $T$, if the faces in $T$ have length at most
eight and the others at most five, then $H$ has three edge-disjoint
oriented $T$-joins with a common signing.
\end{cor}
\begin{proof}
If an exceptional block occurs, give it its exceptional signature
and extend the signs arbitrarily. The negative faces give a failing
$T$. The converse follows from the theorem. A connected bridgeless
cubic graph has no cut vertex, and the only exception of order at
least ten is the nonplanar Petersen graph. For the last assertion
apply Proposition~\ref{shortfaces} to the facial vector
$D=\bd x/3$ of the coloring divided by six.
\end{proof}

\topic{A lower bound from three spanning trees}
Suppose that $D$ is the union of three edge-disjoint spanning
trees of $H$ and write $U=E(H)\sm D$. For each even $T$ and every
assignment of values $0,\pm1$ on $U$, the extension theorem
\cite[Corollary~4.3]{Flow} gives a vector $x$ extending these values
with $\bd x\equiv0\pmod3$ and $O(\supp x)=T$. To see how the parity
is imposed, choose the tree $R\subset D$ from that corollary. Use
every edge of $D\sm R$ and the unique subset of $R$ completing the
desired parity. The theorem permits arbitrary signs on this subset
and supplies the remaining signs on $D\sm R$.

For a connected signed plane graph with dual $H$ take $T$ to be
the negative faces.
Theorem~\ref{dualthree} gives at least $6\cdot3^{|U|}$ six-label
colorings, with arbitrary errors on the edges dual to $U$. The
packing exists in particular at girth at least six. Indeed each
nonempty dual cut contains a primal cycle, so every partition into
$j\ge2$ parts has at least $3j$ crossing edges. Apply the
Nash--Williams--Tutte theorem \cite{NWT,Tutte}. A connected
cubic plane graph with $f$ faces has only $3f-6$ edges by Euler's
formula, fewer than the $3(f-1)$ needed for this packing.

\section{Odd girth nine and the five-cycle}\label{sec:five}

Throughout this section $G$ is a simple subcubic plane graph of odd
girth at least nine, with all edges negative. We seek a map to $C_5$.

\subsection{Reduction to short strings}

A map to $C_5$ assigns labels in $\Z/5$ with steps $\pm1$ on edges.
As at the end of Section~\ref{sec:parity}, summing the steps gives
the possible endpoint differences on a path of length $k$.
\begin{equation}\label{diff}
\begin{array}{c|cccc}
 k&1&2&3&\ge4\\ \hline
 \text{differences in }\Z/5&\pm1&0,\ \pm2&\pm1,\ \pm2&\text{all}
\end{array}
\end{equation}
Maps of blocks can be translated to agree at cut vertices. Isolated
vertices and single edges pose no difficulty. Each cycle maps to $C_5$
since it has even length or length at least nine.

In any other block $B$ the \emph{branch vertices} have degree three
in $B$. The paths joining them with degree-two interiors partition
$E(B)$ into strings. No string can return to its initial vertex,
since this would be a cut vertex of $B$. Delete strings of length at
least four. Among remaining strings with the same ends keep a shortest
one. Indeed, two such strings form a cycle of length at most six,
so their lengths have the same parity. They are equal or have lengths
one and three, and \eqref{diff} shows that the shorter constraint
implies the longer.

The \emph{short-string skeleton} $B_0$ has the branch vertices of $B$
and one edge per retained string, marked with its length. It is simple,
subcubic and plane. Give edge $e$ the sign $(-1)^{|P_e|}$. Call a length-one edge
\emph{direct}. For $X\subseteq
B_0$ write $\widetilde X$ for its expansion in $B$.

\begin{lem}\label{reduction}
If $\widetilde X$ maps to $C_5$ for every block $X$ of $B_0$, then
$B$ maps to $C_5$.
\end{lem}
\begin{proof}
Fit the maps together at cut vertices in each component. Every branch
vertex now has a label. The discarded strings extend independently
by \eqref{diff}.
\end{proof}

\Needspace{20\baselineskip}
\subsection{Winding and density tests}

\begin{thm}[Three tests for a map to $C_5$]\label{fourteen}
Let $G$ be a simple subcubic plane graph of odd girth at least nine.
Then $G$ maps to $C_5$ if each two-connected noncycle block $X\notin\E$ of
each short-string skeleton satisfies at least one of the following
conditions, with the choice allowed to vary by block.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every cycle $C$ in $X$ satisfies $L(C)\ge5\,\wmax(C)$.
\item $X$ has at most fourteen direct edges.
\item $2z+q\le10$ and $X$ has a six-label coloring for which every
directed cycle of nonzero errors satisfies $3L(C)\ge5m(C)$. Orient
each nonzero error to give $+1$.
\end{enumerate}
For \textup{(1)} it suffices that $2z+q\le5$. Here
$z=\sum_{x:\,\deg_1(x)>0}(\deg_1(x)-1)$, where $\deg_1(x)$ counts
direct edges at $x$ in $X$, and $q$ counts length-two edges of $X$
whose ends both lie on direct edges of $X$.
\end{thm}

\begin{proof}
By Lemma~\ref{reduction} we need only map the expansions of the
blocks of $B_0$. For an isolated vertex, an edge or a cycle this
follows from \eqref{diff}. Let $X$ be any other block.
Exceptional blocks and condition (1) are covered by Theorem~\ref{targets}.

\step{The winding tests}
Consider either $W=\wmax(C)$ or $W=|W(C)|$ for the coloring in
(3). A failure $L(C)<5W$ requires $W\ge2$, since $W=1$ would give
an odd cycle of length less than five. Write $m=m(C)=3W+j$, $j\ge0$,
and count the edges of each length by $n_1,n_2,n_3$. Since
$L(C)\equiv W\pmod2$, we have $2m-n_1+n_3=L(C)\le5W-2$, hence
\begin{equation}\label{n1}
 n_1\ge W+2+2j+n_3 .
\end{equation}
The $n_1$ direct edges divide $C$ into $n_1$ gaps. Each empty gap
uses a distinct vertex with at least two direct edges, so there are
at most $z$ empty gaps. At most $q$ gaps consist of a single length-two
edge. Give length-two edges weight one and length-three edges weight
two. Every other gap has weight at least two. Thus
$n_2+2n_3\ge 2n_1-2z-q$, giving
\[
 2z+q\ge 2n_1-n_2-2n_3=3n_1-m-n_3
 \ge 6+5j+2n_3\ge6 .
\]

This proves the assertion for $2z+q\le5$. If $2z+q\le10$ then
$j=0$, so for the fixed coloring every error on a failing cycle
contributes the same unit in one traversal. Thus $C$ is directed
and $3L(C)<5m(C)$, contrary to (3). Apply Theorem~\ref{targets}
with this coloring.

\step{Condition \textup{(2)}}
Suppose $\widetilde X$ has a subgraph $F$ minimal without a map
to $C_5$. It is $5/2$-critical in the terminology of Dvo\v r\'ak and
Postle. Their density theorem \cite[Theorem~6]{DP} gives
\begin{equation}\label{DPbound}
 5|V(F)|-4|E(F)|\le1 .
\end{equation}
The exceptions are $C_3$ and their graphs $E_1,E_2$, both of which
contain a five-cycle. All three are excluded by odd girth.

The graph $F$ is two-connected since block maps can be translated
to agree and every proper subgraph maps to $C_5$. Minimum degree two forces each string
to occur in full or
not at all. Let $X_F$ consist of the retained edges of $X$ and their
ends, keeping even those branch vertices that now have degree two.
Write $n,m$ for its vertex and edge counts, $s$ for its number of
direct edges and $k$ for its number of length-three edges. Then
\[
 |E(F)|=2m-s+k,\quad |V(F)|=n+|E(F)|-m,\quad
 d=3n-2m\ge0 .
\]
By Euler's formula $F$ has $f=m-n+2$ faces. Substitution into
\eqref{DPbound} gives
\begin{equation}\label{count}
 1\ge5n-3m-s+k=(f-2)+2d-s+k .
\end{equation}
Corollary~\ref{few}(a) would map $F$ to $C_5$ if it had at most
sixteen odd faces. Their number is even, so $f\ge18$. Consequently
\begin{equation}\label{fifteen}
 s\ge f-3+2d+k\ge15,
\end{equation}
contradicting (2).
\end{proof}

For example, (1) holds when the direct edges form a matching and at
most five length-two edges join their ends. For a given coloring, test (3) asks only for the absence of a
negative directed cycle with edge weights $3|P_e|-5$. When $2z+q=6$,
a failure would force equality in the gap count, so every one of the
$q$ length-two edges must occur and $n_3=0$. A zero error on any
one of those edges therefore suffices.

\subsection{The last two cases of the direct-edge bound}

\begin{thm}[Sixteen direct edges, computer-assisted]\label{direct}
In condition \textup{(2)} of Theorem~\ref{fourteen} one may replace
fourteen by sixteen. In particular, $G\to C_5$ if each block of $G$
has at most sixteen edges joining vertices of degree three in that block.
\end{thm}
\begin{proof}
Suppose that some block $X$ with at most sixteen direct edges has an
expansion that does not map to $C_5$. Choose a minimal obstruction $F$
as in the proof of Theorem~\ref{fourteen} and use the notation of
\eqref{count}.
Since $s\le16$, \eqref{fifteen} forces $d=0$. Consequently $X_F$
is cubic and exhausts the connected subcubic graph $X$. We have
$m=3f-6$ and $18\le f\le19$. If $f=18$, all faces are odd, so
$2|E(F)|\ge162$. If $f=19$, then $s=16$ and $k=0$. Using
$|E(F)|=2m-s+k$ leaves the following possibilities.
\begin{center}
\begin{tabular}{@{}crrrrrl@{}}
\toprule
Case & $f$ & $n$ & $s$ & $k$ & $|E(F)|$ & Face lengths in $F$\\
\midrule
A&18&32&15&0&81&All nine\\
B&18&32&16&1&81&All nine\\
C&19&34&16&0&86&Eighteen odd, one even\\
\bottomrule
\end{tabular}
\end{center}
In A each $i$-face of $X$
has $2i-9$ direct edges, so $i\ge5$. Euler's formula gives at least
twelve pentagons, each with one direct edge. In C the even face may
be shorter than ten, allowing some odd faces to be longer than nine.

The dual $J=X^*$ is a loopless plane triangulation, possibly with parallel links, of
minimum degree at least three. Its edges have lengths $1,2,3$ inherited from the
strings. Replacing each link by that many copies gives $F^*$. At eighteen vertices the
weighted degrees are nine. At nineteen they are at least nine and odd, except for one
even degree at least four. They sum to $172$ in the latter case. The unweighted degree
in A is at least five. In B only the ends of the unique length-three edge may have
degree four, and none has lower degree. In C only the even vertex can have degree below five.

For every assignment satisfying these degree and length constraints, the computation in
Appendix~\ref{app:finite} constructs integers $a_e$ on the reference directions of $J$
satisfying
\begin{equation}\label{cert}
 a_e\in\{-l_e,-l_e+2,\ldots,l_e\},\qquad \bd a(v)\equiv0\pmod5\quad(v\in V(J)),
\end{equation}
where $l_e$ is the length of the string. Orient $(l_e+a_e)/2$ copies
forward and the rest backward. The corresponding primal steps $\pm1$
sum to zero modulo five around every face, hence around every cycle.
Integration gives a map of $F$ to $C_5$, a contradiction.
\end{proof}

In fact every critical subgraph in a larger block must use at least
seventeen direct edges. If $d=0$ it exhausts the block and the theorem
applies. If $d\ge1$ then \eqref{fifteen} already gives $s\ge17+k$.

\Needspace{19\baselineskip}
\subsection{A family with arbitrarily many direct edges}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.84]
\foreach \i in {0,...,5}{\coordinate (u\i) at ({90-60*\i}:2.35); \coordinate (v\i) at ({90-60*\i}:1.15);}
% outer edges u_i u_{i+1}: even i length 1, odd i length 3
\foreach \i/\j in {0/1,2/3,4/5}{\draw[plus] (u\i)--(u\j);}
\foreach \i/\j in {1/2,3/4,5/0}{\draw[neg] (u\i)-- node[fill=white,inner sep=1pt,slab]{3} (u\j);}
% inner edges v_i v_{i+1}: even i length 3, odd i length 1
\foreach \i/\j in {1/2,3/4,5/0}{\draw[plus] (v\i)--(v\j);}
\foreach \i/\j in {0/1,2/3,4/5}{\draw[neg] (v\i)-- node[fill=white,inner sep=1pt,slab]{3} (v\j);}
% spokes: even 2, odd 3
\foreach \i in {0,2,4}{\draw[neg] (u\i)-- node[fill=white,inner sep=1pt,slab]{2} (v\i);}
\foreach \i in {1,3,5}{\draw[neg] (u\i)-- node[fill=white,inner sep=1pt,slab]{3} (v\i);}
\foreach \i in {0,...,5}{\node[vx] at (u\i) {}; \node[vx] at (v\i) {};}
\foreach \i [evaluate=\i as \a using {90-60*\i}] in {0,...,5}{\node[lab] at (\a:2.68) {$u_\i$}; \node[lab] at (\a:.8) {$v_\i$};}
\end{tikzpicture}
\caption{The prism of Example~\ref{prism} for $s=3$. The thick edges are direct. The numbers are the lengths of the other edges.}
\label{fig:prism}
\end{figure}

\begin{ex}\label{prism}
Take the prism over a $2s$-cycle for $s\ge3$, with vertices $u_i,v_i$
indexed modulo $2s$. Assign lengths as in Figure~\ref{fig:prism}.
\[
\begin{array}{c|ccc}
i&u_iu_{i+1}&v_iv_{i+1}&u_iv_i\\ \hline
\text{even}&1&3&2\\
\text{odd}&3&1&3
\end{array}
\]
Each lateral face expands to length nine and each cap to length $4s$.
There are $2s$ direct edges. On a cycle of $m$ edges write $n_i$ for
the number of length-$i$ edges. The direct edges form a matching, so
$n_1\le n_2+n_3$. At the odd-index end of each direct edge both other
edges have length three. Charging that end to the next edge there
gives $n_1\le2n_3$. Hence
\[
 4L-7m=(n_2+n_3-n_1)+2(2n_3-n_1)\ge0 .
\]
The prism is bipartite and its only four-cycles are the lateral faces.
All other cycles have $m\ge6$ and expand to length at least $7m/4>10$.
Thus the odd girth is nine and $L\ge7m/4\ge5\wmax(C)$.
Test (1) therefore applies for arbitrarily large $s$.
\end{ex}

For any connected $G$ covered by Theorem~\ref{fourteen} or~\ref{direct}, the dual
has a circular $5/2$-flow by Proposition~\ref{hom} and Lemma~\ref{modorient}.
If all faces have length nine, Proposition~\ref{shortfaces} gives
five edge-disjoint joins with common signs and the orientation has
imbalance $\pm1$ at each vertex.

\topic{Seven joins in the prism dual}
In Example~\ref{prism} sign the $2s$ lateral faces alternately, with
zero on the caps. For a shore of absolute discrepancy $j$, the links
between consecutive lateral faces contribute at least $5j$ to the
cut. Indeed, they form a bipartite $5$-regular multigraph with the
two signs as parts, so internal contributions cancel in the signed
degree sum. If the caps are together, the other side contributes
at least $4j$ cap links. If separated, at least one cap link per
lateral face crosses, giving $2s\ge2j$. Thus every cut has size at
least $7j$, with equality for the positive faces and the cap joined
to each of them by three links. Lemma~\ref{joins} and
Lemma~\ref{modorient} give seven edge-disjoint oriented joins with these signs
and a circular $7/3$-flow with this imbalance. Seven is optimal for this signing.

\Needspace{15\baselineskip}
\section{Eighteen odd faces}\label{sec:questions}

Does every connected plane graph of odd girth at least nine with
eighteen odd faces map to $C_5$? This is the first count beyond
Corollary~\ref{few}(a). We record the constraints on a counterexample
to explain why the computation for subcubic graphs leaves this question
open.

\begin{prop}\label{plane:18}
If there is a counterexample, there is one with $65$ vertices,
girth at least eight and eighteen faces, all of length nine.
Its dual has edge multiplicity at most three and admits a bisection
with $19$ internal edges on each side and $43$ crossing edges.
The bisection signs satisfy every inequality in \eqref{Dp} for $p=5$
except the one separating the two classes.
\end{prop}
\begin{proof}
Let $G$ be a counterexample. Its dual $G^*$ has eighteen odd vertices
and every odd cut has size at least nine. By Proposition~\ref{hom},
$\D_5(G^*,O(G^*))$ is empty. The plane case of \cite[Proposition~8.1]{Flow}
gives a connected loopless $9$-regular plane multigraph $H$ on
eighteen vertices with minimum cut at least eight, the stated
multiplicity and bisection, and no orientation of imbalance divisible
by five. Its dual cannot map to $C_5$ by Proposition~\ref{hom} and
Lemma~\ref{modorient}. This dual has $81$ edges and eighteen faces
of length nine, hence $65$ vertices. Every cycle gives a cut of $H$,
so the girth is at least eight.
\end{proof}

The reduction gives no bound of three on the degrees of the primal
graph. In contrast, the proof of Theorem~\ref{direct} uses that bound
to force a cubic skeleton before enumerating triangulations.
Can the signs in Proposition~\ref{plane:18} always be repaired by
exchanging one vertex from each side? The minimum-cut test in
\cite[Proposition~7.6]{Flow} checks any proposed exchange.

\appendix

\section{Finite verification for the direct-edge bound}\label{app:finite}

We verify the three cases in Theorem~\ref{direct}. A map here is a
graph embedded on the sphere, with the cyclic orders at its vertices.
We generate the simple triangulations and the ones with parallel
links separately, then handle their lengths and orientations in the
same way. We impose only the necessary degree conditions, so every
candidate is included even without testing the odd-cut bounds.

\subsection{Simple triangulations}
In a simple triangulation of order at least five, a degree-three vertex can be deleted
and later inserted in the resulting triangular face. Two degree-three vertices cannot
be adjacent, since their common tetrahedron would then have all four faces empty. A
link with just the two facial common neighbors can be contracted, suppressing the two
duplicate links. The inverse splits a vertex at two positions of its cyclic neighbor
list. The chosen ends are common to the two new vertices. The two open arcs go to
different vertices, joined by a new edge. Both arcs must have at least one internal
neighbor if the new vertices are to have degree at least four. A link incident with a
vertex strictly inside an innermost separating triangle has only its facial common
neighbors, since an extra common neighbor would give a smaller separating triangle. If
there is no separating triangle every edge has that property. These operations generate
all simple triangulations starting at $K_4$.

For orders eighteen and nineteen the following smaller recursion suffices. In a
triangulation of minimum degree four, contract a link whose two opposite vertices both
have degree at least five and which has no other common neighbor. The new vertex has
degree at least four and only the opposite vertices lose degree. If necessary, use the
following alternative operation.
\begin{lem}\label{gen}
A simple spherical triangulation of minimum degree four is the octahedron, admits such
a contraction, or has a triangular face of a smaller triangulation filled with the
three interior vertices of an octahedron. The smaller triangulation has minimum degree
four except possibly for one vertex of degree three.
\end{lem}
\begin{proof}
If there is a separating triangle, work inside an innermost one. Its interior has more
than one vertex by minimum degree. Each boundary vertex has at least two interior
neighbors. A sole neighbor would be the common third vertex of the two bordering
internal faces, and the remaining inner triangle would be separating unless the
neighbor were alone. Each boundary vertex also has an exterior neighbor and therefore
degree at least five. Without a separating triangle use the whole sphere and regard
every vertex as interior.

If the interior vertices all have degree at least five, contract any link incident with
one of them. If some interior vertex of degree four has no neighbor of degree four, any
incident link works. Otherwise take an edge between two interior vertices of degree
four. Either it can be contracted or it lies in a facial triangle of three degree-four
vertices. Across the three edges of this face there are three distinct opposite
vertices, since repetition would force a degree-three corner. The rotations at the
three corners force the three opposite vertices to form a triangle bounding the
octahedral patch. Remove the patch. The remainder is a triangle only in the octahedron
case. Otherwise its minimum degree is at least three, and only the three outer corners
could now have degree three. They are pairwise adjacent, so at most one does, except in
a tetrahedron. A tetrahedron remainder would have a fourth degree-three vertex
unchanged in the original graph, impossible.
\end{proof}

For an intermediate triangulation with just one degree-three vertex, delete that vertex
and later reinsert it. Only its three neighbors can drop below degree four, with at
most one dropping to three by the same adjacency argument. The five-vertex
triangulation has two degree-three vertices and is never required. The six-vertex
starting graph of minimum degree four is the octahedron. If the target allows $b$
vertices of degree four at order $N$, discard a minimum-four state at order $j$ only
when it has more than $b+3(N-j)$ degree-four vertices. Each single addition can remove
at most three old vertices from the degree-four count. The patch insertion has the same
property over its three steps. The generator uses $(N,b)=(18,2),(19,1)$, including in
the latter run a final degree-three insertion covering every old degree-four vertex on
its face.

The program names vertices in breadth-first order from a directed edge, reading each
rotation from its parent. The ordered lists of named neighbors, with their lengths,
determine the map. Minimizing this code over both senses and a degree-selected set of
initial darts eliminates copies. Retaining some duplicates is harmless. As a
cross-check, the minimum-five subsets of the simple map lists have sizes $12$ at order
eighteen and $23$ at order nineteen. These agree with the triangulation entries of
\cite[Table~15]{BM}. This check covers only those subsets.

\subsection{Parallel links}
Split the sphere along a digon and identify its two boundary links on each side. This
gives two triangulations with a marked link each, and the marked links are kept as two
different links on reassembly. Both open sides contain vertices. Split recursively to
get simple pieces, allowing a triangle as a piece. If a piece has $h$ vertices it
contributes $h-2$ to the total order minus two. A leaf piece has two attachment
vertices. Every other vertex retains its degree in the full map. A triangular leaf is
excluded by minimum degree three.

Call an interior vertex deficient if its degree is below five. For a simple piece with
marked link $uv$, let $D=\sum_{z\ne u,v}(5-d(z))_+$. The unrestricted small generator,
starting at $K_4$, gives the following counts. Each entry in the last two rows counts
maps admitting at least one such marking.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Order&4&5&6&7&8&9&10&11&12&13\\
\midrule
All&1&1&2&5&14&50&233&1249&7595&49566\\
$D=0$&0&0&0&0&0&0&0&0&1&2\\
At most one deficient vertex&0&0&0&0&1&2&5&15&48&142\\
\bottomrule
\end{tabular}
\end{center}
The same search finds no marking with $D\le2$ below order eight, including the
possibility of two degree-four exceptions in B. Only one leaf can contain a deficient
interior vertex. In B any such vertex must meet the unique length-three edge, and the
interiors of distinct leaf pieces cannot be adjacent. In C there is only one
exceptional vertex.

Every leaf contributes at least six to the order minus two, and all but at most one
contribute at least ten. Since the total is sixteen or seventeen, there are exactly two
leaves.
Their orders are $(8,12)$, $(8,13)$ or $(9,12)$, with at most one
intervening triangle. The triangle, if present, uses distinct attachment edges, since
otherwise its third vertex retains degree two. For each allowed marking
the program tries both endpoint identifications at each attachment,
including both choices on the intermediate triangle.

\subsection{Lengths and directions}
At order eighteen all weighted degrees are nine. In A start all edges
at length two. In B first choose the unique length-three edge, then
start the rest at length two. At order nineteen choose the even vertex.
The lower bounds $4,9,\ldots,9$ sum to $166$, so distribute three
increments of two to obtain every possible degree sequence of sum $172$.

For each sequence the number of length-two edges to shorten at each
vertex is prescribed. Branch on shortening or retaining an edge,
discarding a branch only when some residual count is negative or exceeds
the number of undecided incident edges. For every complete assignment
a second search finds the values in \eqref{cert}. The program checks
the ranges and recomputes every modular sum from scratch. Failure to
find or verify a witness stops the run.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Map list & Records & A & B & C\\
\midrule
Simple, order 18 &1,799&14,363&463,355&0\\
Simple, order 19 &1,720&0&0&111,883,734\\
Digon assemblies &1,044&0&0&1,643,220\\
\bottomrule
\end{tabular}
\end{center}
The table counts records and length assignments, including repeated
isomorphism types. All $114{,}004{,}672$ assignments passed
\eqref{cert}. An independent recursion on the same map lists
eliminates one vertex at a time and distributes its required number
of short edges simultaneously. It reproduces the three length totals.
Map coverage rests on the generation argument above.

\topic{Reproduction}
In the accompanying \texttt{verification} directory run
\texttt{sh reproduce.sh} to generate the maps, check the witnesses,
recount and compare the outputs with the records. The option
\texttt{replay} uses the saved maps. The separate command
\texttt{python3 verify\_witnesses.py} checks four sample witnesses
covering A, B and C. See \texttt{README.txt} for the file formats.

\room{8\baselineskip}
\section*{Acknowledgments}
The weighted estimates and the results on odd faces in
Sections~\ref{sec:plane}--\ref{sec:parity} grew out of joint work
with Reza Naserasr \cite{JN}. I thank him for permission to publish
this material here and for his preprint \cite{N}, whose splitting
and contraction argument underlies the routing theorem in \cite{Flow}.

\section*{AI disclosure}
The author used Astra 6.3 to assist in preparing the manuscript. The author has
verified all results, proofs and references and takes full responsibility for the
content of the paper.

\end{document}